%% file: T151_A_Rev5.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.96in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\G}{\mathcal G}
\newcommand{\dd}{\mathrm d}
\newcommand{\LO}{\mathrm{LO}}
\newcommand{\J}{\mathrm J}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sinc}{\operatorname{sinc}}
\title{Independent finite-mean phase references in binary optical discrimination:\\
Order versus full-coefficient recovery}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{December 27, 2026}
\hypersetup{pdftitle={Independent finite-mean phase references in binary optical discrimination},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
We ask whether an independently prepared optical phase reference of finite mean photon number can recover the unrestricted single-use, small-angle discrimination coefficient. The signal and reference are two single modes with separate mean caps $E,R$, the alternative is a known nonzero number rotation, and terminal effects conserve total number. The input is the same under both hypotheses and has a specified relative preparation convention. Writing $h$ for the absolute angle, we prove the full separate-mean upper bound
$\min\{1,h\sqrt{ER},\sqrt{KEh},\sqrt{KRh}\}$, valid even for arbitrary joint inputs, where $K=2\sup_{x>0}\sin^2(x)/x$. Independent vacuum--Fock superpositions and passive photon counting attain a uniform all-cap crossover and the sharp coefficient one of $h\sqrt{ER}$ on every positive subcritical path. At fixed $E>0$, a reciprocal-angle reference cap suffices for order $\sqrt{Eh}$ but the full coefficient $\sqrt K$ is recovered by independent products if and only if $hR\to\infty$. For every bounded scaled cap we give an explicit state-uniform strict deficit, including arbitrary unbounded number tails. The proof uses the unnormalized sector identity and the affinity of two number distributions convolved with the same independent reference law. At each finite positive scaled cap $hR\to\lambda$, the optimized all-SSR independent-product distance divided by $\sqrt{Eh}$ has an exact limit $C_{\rm ind}(\lambda)$, given by an attained one-dimensional measure variational maximum of the affinity of a reference law and its convolution with a phase-weighted signal-energy subprobability. Dropping independence changes the boundary: if $hR\to\lambda\in[0,\infty]$, the optimal joint-input distance divided by $\sqrt{Eh}$ converges to $\sqrt{g(\lambda)}$, where $g(\lambda)=4\sin^2(u/2)/u$ (continuously zero at $u=0$), $u=\min(\lambda,2x_*)$, and $\tan x_*=2x_*$ with $0<x_*<\pi/2$. Thus a finite scaled cap $2x_*$ already suffices for full joint-input recovery. The independent coefficient is strictly smaller than $\sqrt{g(\lambda)}$ for every finite $\lambda>0$, including below the joint full-coefficient threshold. In the sequential limit (first the small-angle limit at fixed finite $\lambda$, then $\lambda\to\infty$), the sharp independent coefficient deficit satisfies $\lambda^2[\sqrt K-C_{\rm ind}(\lambda)]\to 2\sqrt K\,(2x_*)^2 a_{\rm A}^3/27$, where $-a_{\rm A}$ is the first negative zero of the Airy function. The converse controls arbitrary changing phase-weighted signal laws and mean-only reference laws, and a dilated squared Dirichlet Airy amplitude gives asymptotically sharp recovery. Restricting the independent reference to a coherent state of exact mean $R$ changes the scale to $h\sqrt R$. For fixed $E>0$, the subcritical distance is asymptotic to $2^{1/4}e^{-1/4}h\sqrt E\,R^{1/4}$. The same coherent-reference subcritical coefficient is attained by one passive $U(2)$ interferometer and two-output photon counting, using a rare coherent superposition and a tuned parity read. In contrast, every literal vacuum--Fock signal has vanishing distance in this normalization, uniformly over its number gap and passive setting. At $h\sqrt R\to\lambda\in(0,\infty)$ the coefficient of $\sqrt{Eh}$ is $\max_{u>0}\sqrt{f(\lambda u)}e^{-u^2/8}$, where $f(s)=4\sin^2(s/2)/s$, with a unique optimizing limiting energy atom. Full coherent recovery requires $h\sqrt R\to\infty$, rather than $hR\to\infty$. No exact finite-$\lambda$ maximizing reference law for the arbitrary-law optimization, uniform simultaneous finite-angle expansion, or general passive-optical optimality beyond the established subcritical limits is asserted. All results concern a lossless mean-only model with the relative preparation convention granted, not free phase calibration or creation of local coherence.
\end{abstract}

\section{Introduction}

Optical discrimination with an unrestricted measurement and discrimination relative to an explicitly supplied finite reference are distinct resource problems. In the former, the half energy-constrained channel distance of identity and a number rotation can have a square-root small-angle law even at fixed mean signal number. Rare, high-number components can contribute substantially to this law. In the latter, a common number superselection rule (SSR) allows the receiver to access coherences within a total-number sector but not between sectors. If the reference is independently supplied and separately energy constrained, how much reference resource is needed to recover not merely the asymptotic order, but the unrestricted numerical coefficient?

The problem is single-shot binary hypothesis testing, not local estimation or quantum Fisher information (QFI). The distinction matters: conclusions based on a coherent local oscillator, a bound on maximum photon number, or a number variance are not automatically mean-only necessary conditions for arbitrary non-Gaussian reference states. Likewise, allowing arbitrary joint preparation is a relaxation of initial independence, not a means of manufacturing an independent phase token.

Several ingredients are well established. The common-$U(1)$ twirl and invariant relational measurements belong to the theory of quantum reference frames \cite{bartlett2007}. Branford and Rubio \cite{branford2021}, particularly their Eq.~(7) and Appendix A, analyze paired identical vacuum--Fock superpositions whose total-number projection includes a NOON sector. Their precision analysis and discussion of rare informative events are directly relevant: the matched local sparse mechanism below is already present there. Bartlett \emph{et al.}\ \cite{bartlett2009}, Eqs.~(48), (56)--(57), use a uniform finite number superposition as a phase token for a qubit, with loss at the edge sectors. The broad reference construction below is the corresponding large-gap version, not a new token state. Miyadera, Loveridge, and Busch \cite{miyadera2016}, Theorem~2, give an accuracy--size tradeoff involving reference number spread and approximation of absolute effects. Its variance-based resource measure and task are different from uniform first-moment control of a vanishing binary optimum. Jarzyna and Demkowicz-Dobrza\'nski \cite{jarzyna2012} distinguish interferometric QFI with and without external phase references. Becker \emph{et al.}\ \cite{becker2021}, Theorem~1, establish the pure-probe energy-constrained unitary discrimination formula with unrestricted readout (their full norm is twice our distance). Nair \emph{et al.}\ \cite{nair2012}, Theorems~4--5, analyze symmetric phase discrimination with signal-only or combined mean constraints and unrestricted measurements. The latter results do not impose the two separate caps together with invariant readout considered here. Mean-energy Airy number amplitudes for phase optimization are known \cite{summy1990}; the canonical phase asymptotic constant of Berry \emph{et al.}~\cite{berry2012} is $k_C=2(a_{\rm A}/3)^{3/2}$. The square of this phase-error constant is the same half-line kinetic minimum appearing below, but their adjacent-number overlap does not give a sharp converse for an optimized mixture of phase-weighted shifts.

Tyc and Sanders \cite{tyc2004} derive homodyne quadrature measurements from photon counting with a coherent local oscillator and analyze finite-oscillator corrections. That receiver-specific problem does not give the sharp mean-only optimum over all invariant effects with arbitrary rare high-number signal components.

The contribution is a resource-boundary comparison in one frozen operational contract. First, a separate-mean inequality and a physical sparse-product receiver establish matching orders at \emph{all} caps and a sharp joint-subcritical coefficient. Second, the same order threshold does not suffice for full-coefficient recovery: the independent reference must have diverging scaled mean, despite permitting arbitrary tails. Third, replacing independent products by arbitrary joint states yields an exact critical limiting coefficient, with a finite full-coefficient threshold. Fourth, at every finite positive scaled reference cap we obtain an attained variational expression for the independent-product limiting coefficient, by a compactification of signal-energy weights and a recovery on the physical integer grids. The independent coefficient is strictly smaller than the joint coefficient even below the joint full-coefficient threshold. Fifth, after taking the finite-critical small-angle limit, we determine the exact large-$\lambda$ deficit of the full independent coefficient. The known Airy kinetic minimum enters with the binary-discrimination prefactor $\sqrt K s_*^2/2$. The additional step is a sharp measure-level converse for the optimizing changing signal mixture: phase-weight tails, a test-function displacement limit and full-line Sobolev regularity recover the Dirichlet kinetic constraint without assuming densities or finite second moments. Sixth, restricting the reference to a coherent state changes the full-coefficient mean scale from $h^{-1}$ to $h^{-2}$ (in each case the scaled mean must diverge). The exact critical coefficient follows from a Gaussian-kernel supporting hyperplane; a separate three-way pair-gap estimate gives the sharp subcritical coefficient uniformly even at arbitrarily small angles. Seventh, the coherent-reference subcritical coefficient is achieved using only a single passive two-mode interferometer with photon counts at both outputs. A rare coherent packet implements this coefficient by dark-port parity, whereas the literal vacuum--Fock signal fails uniformly over all passive settings and gaps. This separates a receiver-specific state design from the all-invariant limiting energy atom. The pointwise variance estimate, rank-one identities, scalar concavity, sparse states, affinity semicontinuity, common-kernel processing and cell approximation are standard tools or elementary calculations. Our distinction is the quantified combination under these separate constraints; the discussed precedents do not themselves provide this combined conclusion.

\section{Operational model and results}

Let $\mathcal H_A=\mathcal H_B=\ell^2(\mathbb N_0)$ be the two physical optical modes with number operators $n_A,n_B$. The total number $T=n_A+n_B$ has projections $P_t$ onto the span of $\{\ket{n,t-n}:0\le n\le t\}$. Under the two hypotheses the same input $\rho$ is transformed by identity or
\[
 U_\theta=\exp(-i\theta n_A),\qquad h=\abs\theta.
\]
The known signed alternative $\theta$ is available to the designer. Terminal bounded POVM effects commute with all $P_t$. Define the common pinching and operational distance
\begin{equation}
 \G(X)=\sum_{t\ge0}P_tXP_t,\qquad
 D_\theta(\rho)=\tfrac12\norm{\G(U_\theta\rho U_\theta^\dagger-\rho)}_1.
 \label{eq:distance}
\end{equation}
There is no third accessible system, classical preparation label, adaptive calibration data, or postselection. The mean caps are $\Tr(n_A\rho)\le E$, $\Tr(n_B\rho)\le R$; each is finite and nonnegative at each angle. No second-moment or hard-number constraint is imposed.

Let $d_{E,R}$ be the supremum of \eqref{eq:distance} over $\rho_A\otimes\rho_B$, and $d^{\J}_{E,R}$ the corresponding supremum over arbitrary two-mode states. Let $d^{\LO}_{E,R}$ restrict the product model to passive $U(2)$ followed by photon-number resolution (PNR) at both outputs, with classical processing permitted. The cap, input, and receiver may depend on the angle. The relative preparation convention is specified; an independent unknown relative phase is not part of this model (Sec.~\ref{sec:scope}).

Introduce the constants and functions
\begin{equation}
 c_* = \sup_{x>0}\frac{\sin^2 x}{x},\quad K=2c_*,\quad
 s_*=2x_*,\quad \tan x_*=2x_*,\quad 0<x_*<\pi/2,
 \label{eq:constants}
\end{equation}
\begin{equation}
 b_0(z)=\min\{1,\sqrt z\},\qquad
 f(s)=\frac{4\sin^2(s/2)}s,\quad f(0)=0,\qquad
 g(s)=f(\min\{s,s_*\}),\quad g(\infty)=K.
 \label{eq:functions}
\end{equation}
In particular $K=\sup f$. We reserve $b_0$ for the crossover function, distinct from an auxiliary constant used in the finite-cap converse.

\begin{theorem}[All-cap bounds and endpoint coefficients]\label{thm:all}
For all finite $E,R\ge0$ and all real $\theta$,
\begin{align}
 0\le d^{\LO}_{E,R}(\theta)\le d_{E,R}(\theta)
 &\le d^{\J}_{E,R}(\theta)\notag\\
 &\le\min\{1,h\sqrt{ER},\sqrt{KEh},\sqrt{KRh}\}.\label{eq:upper}
\end{align}
For $0<h\le1$,
\begin{equation}
 \frac{\sin(1/2)}2 b_0(Eh)b_0(Rh)
 \le d^{\LO}_{E,R}(\theta)\le d_{E,R}(\theta)
 \le d^{\J}_{E,R}(\theta)\le \sqrt2\,b_0(Eh)b_0(Rh).
 \label{eq:crossover}
\end{equation}
If either cap is zero the distance is zero. On every positive-cap path with $h\to0$, $Eh\to0$, $Rh\to0$,
\begin{equation}
 \frac{d^{\LO}_{E,R}(\theta)}{h\sqrt{ER}},
 \quad\frac{d_{E,R}(\theta)}{h\sqrt{ER}},
 \quad\frac{d^{\J}_{E,R}(\theta)}{h\sqrt{ER}}\ \longrightarrow 1 .
 \label{eq:sub}
\end{equation}
With $E>0$ and $Eh\to0$, $Rh\to\infty$, the all-SSR product and joint distances divided by $\sqrt{KEh}$ both tend to one.
\end{theorem}

\begin{theorem}[Independent full-coefficient boundary]\label{thm:ind}
Fix $E>0$. For every finite $\Lambda>0$ set
\begin{equation}
 k=\max\{1,\Lambda\},\quad b=1-e^{-1/(4k)},\quad
 \tau=\frac{b}{4}e^{-\Lambda/k},\quad h_0=\frac{kb}{4E}.
 \label{eq:tau}
\end{equation}
For all $0<h\le h_0$ and $0\le R\le\Lambda/h$,
\begin{equation}
 \frac{d_{E,R}(\theta)}{\sqrt{KEh}}\le\sqrt{1-\tau^2}<1.
 \label{eq:deficit}
\end{equation}
In particular, on an arbitrary cap path as $h\to0$,
\begin{equation}
 \frac{d_{E,R(h)}(\theta)}{\sqrt{KEh}}\to1
 \quad\Longleftrightarrow\quad hR(h)\to\infty .
 \label{eq:indiff}
\end{equation}
The deficit is explicit but is not claimed optimal.
\end{theorem}

\begin{theorem}[Joint critical coefficient]\label{thm:joint}
For arbitrary joint inputs and all finite caps,
\begin{equation}
 d^{\J}_{E,R}(\theta)\le\sqrt{h E\,g(h(E+R))}.
 \label{eq:jointupper}
\end{equation}
Fix $E>0$. On every path $hR(h)\to\lambda\in[0,\infty]$ as $h\to0$,
\begin{equation}
 \lim\frac{d^{\J}_{E,R(h)}(\theta)}{\sqrt{Eh}}
       =\sqrt{g(\lambda)}.
 \label{eq:jointlimit}
\end{equation}
On general paths, the full unrestricted coefficient $\sqrt K$ is recovered if and only if $\liminf_{h\to0} hR(h)\ge s_*$. Here $s_*\simeq 2.331122$.
\end{theorem}

For fixed $E>0$, Theorem~\ref{thm:all} shows that order $\sqrt{Eh}$, in the sense of a positive eventual lower fraction, is achieved precisely when $\liminf hR>0$. Theorem~\ref{thm:ind} shows that this is not enough for the full coefficient; Theorem~\ref{thm:joint} gives the different boundary if independence is dropped. A path with subsequences of different scaled caps need not have a limiting normalized distance. All coefficient statements about full recovery refer to a full limit, not just a limsup. On a finite-critical path $hR(h)\to\lambda\in(0,\infty)$, Theorem~\ref{thm:finite-critical-variational} below determines the independent all-SSR limit $d_{E,R(h)}(\theta)/\sqrt{Eh}=C_{\rm ind}(\lambda)+o(1)$ by an attained measure variational maximum, with $0<C_{\rm ind}(\lambda)<\sqrt{g(\lambda)}$. Theorem~\ref{thm:airy-reference} below gives the sharp sequential large-$\lambda$ deficit $\sqrt K-C_{\rm ind}(\lambda)\sim B_*/\lambda^2$, where $B_*$ is defined in \eqref{eq:airy-constants}. This is a refinement of the limiting coefficient, not a simultaneous small-angle error estimate. Theorem~\ref{thm:coh-crossover} below treats a fixed coherent reference law instead of optimizing the reference law, and uses the different scaled resource $h\sqrt R$.

\section{Sector identities and reduction to pure number amplitudes}\label{sec:sector}

The map $\G$ is well defined in trace norm: for positive trace-class $X$ the sum of the traces of its blocks is $\Tr X$, and the resulting convergence extends by decomposition into positive and negative Hermitian parts. It is also the common phase average over $\exp(-i\alpha T)$ and is trace-norm contractive. The average is legitimate as a trace-norm integral by finite-rank approximation and strong continuity. For every allowed effect $M$, $\Tr(MX)=\Tr(M\G(X))$. Conversely the positive spectral projection of the Hermitian trace-zero difference in \eqref{eq:distance} is invariant. Grouping outcomes by sign shows that its positive trace is the largest possible TV over invariant POVMs, so \eqref{eq:distance} is the operational optimum. Equal-prior success is $(1+D_\theta)/2$ and error is $(1-D_\theta)/2$.

For a pure joint input, let $w_{tn}$ be the squared amplitude at $\ket{n,t-n}$; for pure products $w_{tn}=p_nq_{t-n}$, where $p,q$ are the local photon number laws. Write
\begin{equation}
 \begin{aligned}
 S_t&=\sum_n w_{tn}, & O_t&=\sum_n w_{tn}e^{-in\theta},\\
 v(n)&=\abs{1-e^{-in\theta}}^2=4\sin^2(n\theta/2),\\
 F_t&=\sum_n w_{tn}v(n), & Z_t&=S_t-O_t .
 \end{aligned}
 \label{eq:weights}
\end{equation}
Each sum is over $0\le n\le t$. The unnormalized pre- and post-rotation sector vectors both have squared norm $S_t$; their rank-one differences have rank at most two, trace zero, and squared Hilbert--Schmidt norm $2(S_t^2-\abs{O_t}^2)$. Thus their nonzero eigenvalues, if present, are opposite, and the sector half-distance satisfies
\begin{align}
 D_t &= \sqrt{S_t^2-\abs{O_t}^2}
       =2\sqrt{\sum_{n<m}w_{tn}w_{tm}\sin^2((m-n)\theta/2)},\label{eq:pair}\\
 D_t^2&=S_tF_t-\abs{Z_t}^2\le S_tF_t.\label{eq:identity}
\end{align}
Indeed $F_t=2\operatorname{Re}Z_t$, yielding the second identity by expanding $\abs{S_t-Z_t}^2$. Both identities also hold for collinear or zero vectors. They are exact for unnormalized sectors: $D_\theta=\sum_t D_t$ and $D_t\le S_t$, $\sum_t S_t=1$. In particular no normalization by the probability of a favorable sector is allowed.

\paragraph{Mixed states without an extra physical reference.}
A spectral purification of each local density operator can be formed in an auxiliary Hilbert space carrying the trivial $U(1)$ representation; for example $\ket{A}=\sum_i\sqrt{\lambda_i}\ket{a_i}\ket{i}$. Purify $A$ and $B$ independently and lift the number operators, unitary, and $P_t$ by identities on the auxiliaries. Projection onto the two optical-number labels $(n,j)$ has squared norm $p_nq_j$, even if the associated auxiliary vectors are not orthogonal. Distinct optical-number labels are orthogonal, so \eqref{eq:pair}--\eqref{eq:identity} hold for these extended sector vectors too. Tracing out the auxiliaries commutes with the phase and pinching (first on finite sums and then by trace-norm continuity), and contracts the Hermitian trace norm. Hence the extended distance bounds the physical mixed-product distance. Its value is reproduced by the pure optical product with coefficients $\sqrt{p_n}$ and $\sqrt{q_j}$. The means are unchanged by this reduction, as seen by increasing bounded number truncations and monotone convergence.

For joint mixed states a single neutral purification likewise yields $w_{tn}$ equal to the joint optical diagonal probability, and the extended distance is reproduced by a pure optical joint vector with coefficients $\sqrt{w_{tn}}$. These purifications are mathematical upper-bound devices, not physical extra modes, additional readout or free phase tokens. In particular no spectral component is assumed individually to satisfy an averaged cap. The suprema may thus be restricted to pure amplitudes for all-SSR readout. We use the explicit optical constructions below for the passive lower bounds.

\section{The separate-mean converse and the absolute benchmark}\label{sec:upper}

Set $A_t=\sum_n n w_{tn}$ and $B_t=\sum_n(t-n)w_{tn}$. The inequality $\abs{\sin x}\le\abs x$ and \eqref{eq:pair} imply $D_t\le h\sqrt{Q_t}$, where
\[
 Q_t=\sum_{n<m}w_{tn}w_{tm}(m-n)^2\le A_tB_t.
\]
Indeed $(m-n)^2\le m(t-n)$ termwise when $n<m$. Equivalently,
\[
 Q_t=S_t\sum_n n^2w_{tn}-A_t^2
     = A_tB_t-S_t\sum_n n(t-n)w_{tn},
\]
a finite-sector version of the standard bounded-interval variance inequality \cite{bhatia2000}. Writing $e=\sum_t A_t$ and $r=\sum_t B_t$ for the actual optical means, Tonelli and Cauchy--Schwarz give
\begin{equation}
 D_\theta\le h\sum_t\sqrt{A_t B_t}\le h\sqrt{er}\le h\sqrt{ER}.
 \label{eq:geom}
\end{equation}
All terms are nonnegative and the finite partial-sum bound passes to the infinite sum. The argument holds for arbitrary joint weights, not just products. The neutral-purification reduction proves it for mixed states as well. In particular it does not use a global second moment and is not an independence-specific converse.

For any marginal number law $p_n=\sum_{t\ge n}w_{tn}$ of $A$,
\begin{equation}
 F=\sum_tF_t=\sum_n p_nv(n)\le Kh\sum_n n p_n=Khe .
 \label{eq:F}
\end{equation}
The scalar bound follows from \eqref{eq:functions}; $c_*\le1$ since $\sin^2 x\le\min(x^2,1)\le x$ for $x>0$. From \eqref{eq:identity} Cauchy--Schwarz gives $D_\theta\le\sqrt F$. Within a fixed total sector the $A$ rotation equals the opposite $B$ rotation times a scalar, so also $D_\theta\le\sqrt{Khr}$. Together with $D_\theta\le1$ these prove \eqref{eq:upper}. The zero-cap conclusion follows directly from \eqref{eq:geom}.

For clarity, the unrestricted coefficient can be recovered independently of any reference. Without pinching the half-distance of a normalized pure signal is $\sqrt{1-\abs{\sum p_ne^{-in\theta}}^2}$. Its square is $F-\abs{\sum_n p_n(1-e^{-in\theta})}^2\le F$. The same upper bound holds for arbitrary mixed or ancillary-assisted probes by purification and partial trace, with the marginal signal mean. To locate the maximum, put $x=s/2$. For $x\ge\pi/2$, $\sin^2 x/x\le2/\pi$, while its value at $\pi/3$ is $9/(4\pi)>2/\pi$. In $(0,\pi/2)$ the stationary equation is $\tan x=2x$; $\tan x/x$ increases strictly from 1 to infinity, as $x\sec^2 x-\tan x$ increases from zero. This is the unique global maximum and $f$ increases up to $s_*$; it tends to zero at zero and infinity. Also $K\ge f(\pi/2)=4/\pi>1$.

Choose $N$ nearest to $s_*/h$ and signal $\sqrt{1-a}\ket0+\sqrt a\ket N$ with $a=E/N$. Along $h\to0$, $E>0$, $Eh\to0$ this is valid eventually, and its unrestricted squared distance is $a(1-a)v(N)$. Dividing by $KEh$ gives a ratio tending to one. This proves that the unrestricted half-distance equals $\sqrt{KEh}(1+o(1))$ in the asserted regime, not a full-norm or error-probability coefficient.

\section{Independent probes and a physical passive receiver}\label{sec:passive}

For integer $N\ge1$ choose the product of the local states
\begin{equation}
 \sqrt{1-a}\ket0+\sqrt a\ket N,\qquad
 \sqrt{1-b'}\ket0+\sqrt{b'}\ket N,
 \label{eq:sparse}
\end{equation}
where $0\le a,b'\le1$, $Na\le E$, $Nb'\le R$. We use $b'$ for the reference excitation probability. The total sectors 0 and $2N$ are unchanged density operators; only total $N$ contributes. Its unnormalized vector is $x\ket{N,0}+y\ket{0,N}$, where $x=\sqrt{a(1-b')}$, $y=\sqrt{(1-a)b'}$. Formula \eqref{eq:pair} gives
\begin{equation}
 D(N,a,b')=2xy\abs{\sin(N\theta/2)}
 =2\sqrt{ab'(1-a)(1-b')}\abs{\sin(N\theta/2)} .
 \label{eq:witness}
\end{equation}
The factor $x^2+y^2$ is not divided out. This is a product before common averaging; the informative sector does not require a prepared entangled input.

Let a relative path phase $\phi$ and a balanced beam splitter map the input creation operators to output modes $c,d$ as
\begin{equation}
 a^\dagger\mapsto (c^\dagger+d^\dagger)/\sqrt2,
 \qquad b^\dagger\mapsto e^{i\phi}(c^\dagger-d^\dagger)/\sqrt2 .
 \label{eq:bs}
\end{equation}
They implement a number-preserving $U(2)$, using no additional oscillator in the readout model. To avoid ambiguity, the creation operators in \eqref{eq:bs} are distinguished by their dagger from the scalar probabilities. Under hypothesis $\delta\in\{0,\theta\}$ the PNR outcome $(m,N-m)$ has unconditional probability
\begin{equation}
 P_\delta(m,N-m)=\frac{\binom Nm}{2^N}
 \big[x^2+y^2+2(-1)^{N-m}xy\cos(N(\phi+\delta))\big].
 \label{eq:pnr}
\end{equation}
This follows by binomial expansion of the $N$-photon input Fock vectors. Setting $N\phi=\pi/2-N\theta/2$ modulo $2\pi$ gives opposite cosines $+\sin(N\theta/2),-\sin(N\theta/2)$. Summing the absolute probability differences, divided by two, yields exactly \eqref{eq:witness}. The parity sums each equal $1/2$ for $N\ge1$, so total $N$ and parity of the second output suffice.

For completeness the vacuum outcome has probability $(1-a)(1-b')$ in both hypotheses. The $2N$ sector originates only from $\ket{N,N}$, with common phase $e^{-iN\delta}$; its output vector is proportional to $( (c^\dagger)^2-(d^\dagger)^2 )^N\ket{0,0}$ with normalization factor $2^{-N}/N!$ (and an overall phase). At $(2N-2j,2j)$ the probability is
\begin{equation}
 ab'\,\frac{\binom Nj^2(2N-2j)!(2j)!}{4^N(N!)^2},
 \qquad 0\le j\le N,
 \label{eq:double}
\end{equation}
and is zero at odd occupations. These probabilities sum to $ab'$ by unitarity and are identical under the hypotheses. Full normalization is $(1-a)(1-b')+x^2+y^2+ab'=1$. Thus grouping all non-$N$ totals into a third, uninformative outcome is a genuine unconditional measurement. A fair guess in that outcome is consistent with the optimal binary equal-prior success; this is not postselection. The phase setting is fixed in advance, not adapted to the actual hypothesis. The calculation attains the SSR Helstrom distance of this particular witness, not the optimum over all passive receivers or all inputs at finite angle.

\paragraph{Uniform order.}
For $0<h\le1$, choose $N=\lceil1/h\rceil$, $a=\min(E/N,1/2)$, $b'=\min(R/N,1/2)$. Then $1\le Nh\le2$, $N\le2/h$,
\[
 a\ge\tfrac12\min(Eh,1),\quad b'\ge\tfrac12\min(Rh,1),
 \quad 1-a,1-b'\ge\tfrac12.
\]
Using \eqref{eq:witness} and $\sin(Nh/2)\ge\sin(1/2)$ proves the lower bound of \eqref{eq:crossover}, attained by \eqref{eq:pnr}. For the upper bound use \eqref{eq:upper}: if both scaled caps are at most one use the geometric-mean bound; if just one is at most one use its square-root bound and $K\le2$; if both exceed one use the unit bound. This establishes matching uniform orders including highly imbalanced caps.

\paragraph{Sharp subcritical coefficient.}
For every positive-cap path with $h\to0$, $Eh,Rh\to0$, put $M=\max(1,E,R)$, $N=\lceil\sqrt{M/h}\rceil$, $a=E/N$, $b'=R/N$. Then $Mh\to0$, $a,b'\le\sqrt{Mh}\to0$, $Nh\le\sqrt{Mh}+h\to0$. Eventually the probabilities are valid. The exact ratio from \eqref{eq:witness} is
\[
 \frac{D(N,a,b')}{h\sqrt{ER}}=
 \sqrt{(1-a)(1-b')}\abs{\sinc(N\theta/2)}\to1,
 \qquad \sinc u=\frac{\sin u}{u},\quad\sinc 0=1 .
\]
The upper ratio is at most one by \eqref{eq:geom}. The argument cancels the positive caps algebraically before taking limits, so includes caps tending to zero at arbitrary relative rates. Zero caps are handled separately.

\paragraph{Supercritical full coefficient.}
For $Eh\to0$, $E>0$, $Rh\to\infty$, take $N$ nearest $s_*/h$, $a=E/N$, $L=\lfloor2R\rfloor$. The signal is the sparse vector above but the reference is now the independent state
\[
 \frac1{\sqrt{L+1}}\sum_{j=0}^L\ket j.
\]
Its mean $L/2\le R$ is explicit. Since $L/N\to\infty$, eventually the two branches overlap in precisely the total sectors $t=N,\ldots,L$. Each contributes $2\sqrt{a(1-a)}\abs{\sin(N\theta/2)}/(L+1)$, with zero outside. The total distance is
\begin{equation}
 \frac{L-N+1}{L+1}\,2\sqrt{a(1-a)}\abs{\sin(N\theta/2)}.
 \label{eq:broad}
\end{equation}
As $a\to0$ and $Nh\to s_*$, its ratio to $\sqrt{KEh}$ tends to one. The effect is the direct sum of sector Helstrom effects and is allowed. No claim of passive optical implementation is made for this broader-reference receiver. Equations \eqref{eq:upper}--\eqref{eq:broad} prove Theorem~\ref{thm:all}.

\section{Why a finite scaled independent reference cannot saturate}\label{sec:deficit}

The separate-mean bounds allow the full coefficient once a scaled cap is sufficiently large, but do not decide its attainability by independent products. The following affinity argument gives a strict deficit without assuming a maximizing input or estimating high-number tails perturbatively.

\subsection{Phase-weighted total laws}
For independent products let $p,q$ be the local number laws, with actual means $e\le E,r\le R$. They factor \emph{before} the twirl. By \eqref{eq:F}, $F=\sum_t F_t\le KEh$. When $F=0$ the distance vanishes by \eqref{eq:identity}. Otherwise form the probability law
\begin{equation}
 p^v_n=\frac{p_nv(n)}{F}.
 \label{eq:pv}
\end{equation}
The ordinary total law $S$ and the phase-weighted total law $W$ are
\begin{equation}
 S=p*q,\qquad W=p^v*q,\qquad W_t=F_t/F,
 \label{eq:convolutions}
\end{equation}
where $*$ is discrete convolution. The same $q$ in both laws is the independence property. These auxiliary laws are not observed quantum outcomes and $p^v$ is not a physical conditioning operation. Equation \eqref{eq:identity} implies
\begin{equation}
 D_\theta\le\sqrt F\,\mathcal A(S,W),\qquad
 \mathcal A(S,W)=\sum_t\sqrt{S_tW_t}.
 \label{eq:affinity}
\end{equation}
The affinity is unsquared and at most one. Cauchy--Schwarz on $(\sqrt S-\sqrt W)(\sqrt S+\sqrt W)$ gives
\begin{equation}
 \TV(S,W)=\tfrac12\sum_t\abs{S_t-W_t}
 \le\sqrt{1-\mathcal A(S,W)^2}.
 \label{eq:tv-aff}
\end{equation}
Thus a lower bound on auxiliary TV gives an upper bound on the optical distance. The neutral-purification reduction in Sec.~\ref{sec:sector} supplies exactly the same laws for upper-bounding arbitrary mixed products; the formula is also realized by actual pure optical products.

\subsection{A bounded Laplace test}
Fix finite $\Lambda>0$, fixed $E>0$, and the constants in \eqref{eq:tau}. For a law $\nu$ on the nonnegative integers write
\[
 \mathcal L(\nu)=\sum_n \nu_n e^{-hn/k}.
\]
The test takes values in $[0,1]$. If $hR\le\Lambda$, the elementary inequality $1-e^{-z}\le z$ and Jensen for the convex exponential give
\begin{equation}
 \mathcal L(p)\ge1-Eh/k,\qquad
 \mathcal L(q)\ge e^{-hr/k}\ge e^{-\Lambda/k}.
 \label{eq:laplace}
\end{equation}
Only the first moment of $q$ enters; the law may depend arbitrarily on $h$ and have infinite variance. Factorization of Laplace expectations under convolution follows by Tonelli.

Split all states into two cases. If $F\le KEh/2$, then \eqref{eq:affinity} gives ratio at most $1/\sqrt2$. This suffices since $0<\tau<1/4$. Otherwise $F>KEh/2$. For $nh\le1/4$, $v(n)\le (nh)^2\le nh/4$, so
\[
 \sum_{nh\le1/4}p_nv(n)\le Eh/4,
 \qquad p^v\{nh\le1/4\}<1/(2K)<1/2 .
\]
Therefore $\mathcal L(p^v)\le1-b/2$. For $0<h\le h_0=kb/(4E)$, \eqref{eq:laplace} gives
\[
 \mathcal L(p)-\mathcal L(p^v)\ge b/2-Eh/k\ge b/4.
\]
Using \eqref{eq:convolutions},
\begin{equation}
 \mathcal L(S)-\mathcal L(W)
 =[\mathcal L(p)-\mathcal L(p^v)]\mathcal L(q)\ge\tau .
\end{equation}
The absolute difference of expectations of a $[0,1]$ test is at most TV (the positive signed part of the probability difference has mass TV), with no extra factor two. Equations \eqref{eq:tv-aff}, \eqref{eq:affinity}, and \eqref{eq:F} yield
\[
 D_\theta\le\sqrt{KEh}\sqrt{1-\tau^2}.
\]
Both cases hold before optimizing; this proves \eqref{eq:deficit} for all states and all caps in the displayed interval, not merely for a chosen sequence near saturation. No cutoff discards high--high or low--high terms, no expansion in $nh$ is used outside the bound on the weighted low region, and no convergence of the number laws is assumed.

\subsection{Saturation and necessity on arbitrary paths}

As a complementary check, suppose a hypothetical sequence of products attains normalized ratio one. Equations \eqref{eq:F} and \eqref{eq:affinity} force $F/(KEh)\to1$ and $e/E\to1$. The normalized energy-weighted law $\mu_n=np_n/e$ for $n\ge1$ satisfies
\[
 \sum_n \mu_n f(nh)=F/(he)\to K .
\]
Since the unique maximum is at $s_*$ and $f$ vanishes at both endpoints, for every fixed neighborhood of $s_*$ its complement has a strictly smaller supremum. Dividing $K-F/(he)$ by that gap proves concentration of $\mu$ in the neighborhood; $p^v$ is its $f$-reweighting and also concentrates there. For $0<\delta<s_*$, Markov bounds ordinary $p\{nh\ge\delta\}\le Eh/\delta$, while $v\le4$ gives $p\{nh\ge\delta\}\ge F p^v\{nh\ge\delta\}/4=\Omega(h)$. Thus ordinary scaled signal number concentrates at zero with a rare high component, while the phase-weighted number concentrates at $s_*$. On bounded scaled-reference paths the Laplace expectations of these signal laws tend to 1 and $e^{-s_*/k}$ respectively, and \eqref{eq:laplace} prevents the reference convolution from erasing the difference. This explains the obstruction; the nonasymptotic split above does not assume such concentration.

If $hR(h)$ fails to diverge, a sequence approaching zero has $hR\le\Lambda$ for some finite $\Lambda>0$. Equation \eqref{eq:deficit} rules out full normalized recovery on that sequence, including recovery of the optimized supremum. If $hR\to\infty$ the broad independent witness \eqref{eq:broad} and the upper bound match. This proves Theorem~\ref{thm:ind}. Theorem~\ref{thm:ind} by itself does not determine the independent finite-critical coefficient or the sharp gap; the exact limiting variational coefficient is established in Sec.~\ref{sec:finite-critical-variational}. The sharp large-scaled-mean deficit of that limiting coefficient is determined separately in Sec.~\ref{sec:airy-reference}.

\section{Dropping independence: exact critical allocation}\label{sec:joint}

Allow arbitrary joint weights $w_{tn}$ and use \eqref{eq:identity} without factorization. For each sector $t$, $nh\le th$; since $g$ is the running maximum of $f$,
\begin{equation}
 F_t\le h A_t g(th).
 \label{eq:sector-g}
\end{equation}
We verify the needed curvature rather than assume that a single total sector suffices. From $f(s)=2(1-\cos s)/s$,
\[
 f''(s)=\frac{2}{s^3}\big[s^2\cos s-2s\sin s+2(1-\cos s)\big].
\]
The bracket tends to zero at zero and has derivative $-s^2\sin s<0$ for $0<s<s_*<\pi$. Thus $f''<0$ there. Also $f'(s_*)=0$ and $f(s)=s+O(s^3)$ near zero. The flat continuation at $s_*$ matches the derivative; $g$ is bounded, nonnegative, nondecreasing and concave on $[0,\infty)$. In particular its running maximum is already the required concave envelope: mixing total numbers cannot increase the upper bound via Jensen.

By \eqref{eq:identity}, \eqref{eq:sector-g} and Cauchy--Schwarz,
\begin{align}
 D_\theta &\le \sqrt h\sum_t\sqrt{A_t S_t g(th)}
 \le \sqrt{h e \sum_t S_tg(th)}\notag\\
 &\le\sqrt{h E g(h(E+R))}.\label{eq:jensen}
\end{align}
Indeed $\sum_t A_t=e\le E$, $\sum_t S_t=1$, $\sum_t tS_t=e+r\le E+R$, so the last step uses concavity and monotonicity. This accounts for arbitrary allocation across total sectors, including unbounded supports: $g$ is bounded continuous and the total law has finite first moment. All partial sums are controlled by the displayed finite bounds. The proof extends to mixed states by the neutral purification. This proves \eqref{eq:jointupper}; it is not asserted sharp at finite angle.

For fixed $E>0$ and $hR\to\lambda>0$ including $\lambda=\infty$, choose
\begin{equation}
 N=\left\lfloor\min(R,s_*/h)\right\rfloor,\qquad a=E/N,
 \qquad \ket{\Psi_N}=\sqrt{1-a}\ket{0,N}+\sqrt a\ket{N,0}.
 \label{eq:joint-witness}
\end{equation}
This pure physical state lies entirely in one fixed total sector $N$ and is not an independent product. Eventually $N>E$ since $N\to\infty$. Its signal mean is $aN=E$ and its actual reference mean $(1-a)N=N-E\le R$ for every such angle. Cap feasibility is exact, even for rounded $N$ arbitrarily close to the threshold. It need not exhaust the reference cap. Equation \eqref{eq:pair} gives
\begin{equation}
 D_\theta(\ket{\Psi_N})=2\sqrt{a(1-a)}\abs{\sin(N\theta/2)},
 \qquad \frac{D_\theta(\ket{\Psi_N})^2}{Eh}=(1-a)f(Nh).
 \label{eq:joint-d}
\end{equation}
The allowed sector Helstrom effect attains this value. Because $Nh\to\min(\lambda,s_*)$ and $a\to0$, the upper \eqref{eq:jensen} and lower \eqref{eq:joint-d} match. At $\lambda=0$, \eqref{eq:jensen} already gives zero in the $\sqrt{Eh}$ normalization, with nonnegativity providing the reverse bound, so no invalid low-$N$ construction is necessary. At infinity the limit is $\sqrt K$. This proves \eqref{eq:jointlimit} including the exact threshold. The cap envelope over $hR\le\Lambda$ is attained as a supremum at $R=\Lambda/h$ by nesting, and has the corresponding limit.

For arbitrary nonconvergent paths, if $\liminf hR<s_*$, a subsequence with scaled cap bounded below the threshold by a fixed margin makes the upper ratio strictly less than one since $g$ increases strictly up to $s_*$. If $\liminf hR\ge s_*$, then the choice \eqref{eq:joint-witness} obeys $hN\to s_*$ and realizes the full coefficient. This completes Theorem~\ref{thm:joint}.

A rare balanced NOON mixture is not sufficient for the critical claim: for $R\ge E$ its admixture weight $2E/N\le1$ gives $D=(2E/N)\abs{\sin(N\theta/2)}\le Eh$. More generally a rare sector of weight $(E+R)/N\le1$ with signal/reference branch weights $E/(E+R),R/(E+R)$ yields $2\sqrt{ER}\abs{\sin(N\theta/2)}/N$. In the subcritical regime $Eh,Rh\to0$ it is possible to choose $N\ge E+R$ with $Nh\to0$ and recover $h\sqrt{ER}$. The fixed-sector imbalanced state \eqref{eq:joint-witness} instead has a large reference in nearly every trial, aligning the high and low signal branches within the \emph{same} total sector. No argument identifies the optimal separably correlated coefficient; the comparator allows arbitrary initial correlations, including entanglement.

\input{finite-critical-variational}
\input{airy-reference}
\input{coherent-reference}
\input{passive-coherent-reference}

\section{Operational interpretation, limitations, and reproducibility}\label{sec:scope}

\subsection{What the thresholds say}

For fixed $E>0$, the following summary takes $h\to0$ with the same known binary alternative and relative preparation convention. The normalization in the last two columns is $\sqrt{KEh}$.
\begin{center}
\small
\begin{tabular}{@{}p{0.24\linewidth}p{0.34\linewidth}p{0.31\linewidth}@{}}
\toprule
Scaled cap & Engineered independent (all SSR) & Arbitrary joint (all SSR)\\
\midrule
$hR\to0$ & Ratio tends to 0; if $R>0$, $D$ optimum $\sim h\sqrt{ER}$ & Same\\
$hR\to\lambda\in(0,s_*)$ & Ratio $\to C_{\rm ind}(\lambda)/\sqrt K<\sqrt{g(\lambda)/K}$ & Ratio $\to\sqrt{g(\lambda)/K}<1$\\
$hR\to\lambda\in[s_*,\infty)$, finite & Ratio $\to C_{\rm ind}(\lambda)/\sqrt K<1$ & Ratio $\to1$\\
$hR\to\infty$ & Ratio $\to1$ & Ratio $\to1$\\
\bottomrule
\end{tabular}
\end{center}
The zero-cap cases have no informative sector. This separates a need for reciprocal-angle mean reference number for the \emph{order} from the stronger diverging scaled mean for the \emph{coefficient} under independent preparation. The bound \eqref{eq:deficit} is explicitly uniform over bounded scaled caps; the exact finite-positive independent limiting coefficient is determined by \eqref{eq:fcv-maximum}. The arbitrary-joint coefficient is evaluated by \eqref{eq:jointlimit}. Their limiting values differ strictly for every finite $\lambda>0$ by \eqref{eq:fcv-strict}. All three distances match to leading order throughout the positive joint-subcritical regime.

For large finite $\lambda$ the entry for the independent normalized
coefficient is refined by
\[1-C_{\rm ind}(\lambda)/\sqrt K\sim s_*^2T_*/(2\lambda^2).\] Here $T_*$ is defined in
\eqref{eq:airy-constants}, whereas the joint coefficient is exactly
one in this normalization for $\lambda\ge s_*$. This comparison
takes the fixed-$\lambda$ small-angle limit first and then increases
$\lambda$; it is not a rate of convergence along the last row
$hR\to\infty$.

For the fixed coherent reference, the corresponding resource parameter is
$h\sqrt R$, not $hR$. Theorem~\ref{thm:coh-crossover} gives order
$\sqrt{Eh}$ precisely when $\liminf h\sqrt R>0$, full coefficient
precisely when $h\sqrt R\to\infty$, and the subcritical law
$2^{1/4}e^{-1/4} h\sqrt E\,R^{1/4}$. At finite positive coherent
scaled resource, the exact coefficient is \eqref{eq:coh-atom},
strictly below $\sqrt K$. The table above continues to refer to
optimized arbitrary independent references and arbitrary joint inputs;
its $hR$ rows do not describe the fixed coherent preparation.

For that fixed coherent preparation, Theorem~\ref{thm:passcoh} recovers the same subcritical coefficient with a single passive $U(2)$ and ideal PNR at both outputs. This holds along every path $h\sqrt R\to0$ with $R\to\infty$ at fixed $E>0$. The receiver is not a general sector Helstrom measurement; the literal vacuum--Fock signal has a uniform vanishing normalized passive distance, and the sharp passive lower construction uses a rare coherent superposition instead.

\subsection{Experimentally meaningful but mathematical regime}

The sparse witness provides a concrete binary experiment under the model: prepare two local vacuum--Fock superpositions with a specified relative convention, send one through the unknown member of the known binary rotation pair, preset the relative path phase at the midpoint, and count both output modes after a balanced beam splitter. The uninformative totals are retained in the probability law. Equations \eqref{eq:witness}, \eqref{eq:pnr}, and \eqref{eq:double} predict the complete ideal informative and unchanged sector probabilities, with no success-dependent rejection of records. At smaller angles the design may require larger $N$ and increasingly rare signal excitations; this is intrinsic to the mean-only optimum. The predicted distinction is in single-shot TV or equal-prior success, not a sensitivity inferred from postselected estimates. No assertion is made about preparation efficiency, detector imperfections, loss, variance constraints, a hard photon ceiling, or finite optical phase-setting precision.

In particular, arbitrary local number coherences and their relative convention are \emph{granted} as input resources. We do not claim they can be created without cost from local vacua under SSR-covariant operations. An overall phase common to both sources is removed by $\G$ and is irrelevant to these measurements. Two truly unsynchronized sources with independent uniformly random phases instead have density $(\G_A\rho_A)\otimes(\G_B\rho_B)$, where $\G_A,\G_B$ dephase local number. This commutes with $U_\theta$ and yields zero distance at every cap. Even one independent relative phase averaged uniformly suffices in the product model, since a diagonal reference cannot support two distinct signal indices in a common total sector. With an unconstrained unknown fixed relative phase, the null and alternative families are reparameterizations, so no uniform minimax guarantee follows either (a uniform nuisance prior gives identical observed laws). No separate phase-calibration data are implicit in the theorem. These qualifications distinguish the granted coherent preparations from an experimental phase-monitoring receiver, such as the coherent-state discrimination experiment of Bina \emph{et al.}~\cite{bina2016}, which has a different preparation and monitoring contract.

The passive lower construction proves witness-specific Helstrom attainment and the subcritical coefficient in the passive subclass; all-SSR upper bounds are not claims of arbitrary passive readout optimality. The finite-critical arbitrary-law product coefficient for all-SSR effects is given by \eqref{eq:fcv-maximum}; its maximizing reference law, closed-form value and passive analogue are not identified. For the coherent restriction, \eqref{eq:coh-atom} identifies a unique limiting energy atom, not a finite-angle signal optimizer. The coherent all-SSR vacuum--Fock witness uses the direct sum of sector Helstrom projections, without postselection. Theorem~\ref{thm:passcoh} shows that the literal vacuum--Fock family cannot recover its subcritical leading coefficient with passive photon counting, while the rare coherent superposition in \eqref{eq:passcoh-signal} does. The tuned splitter \eqref{eq:passcoh-splitter} and parity of the actual output counts yield the lower bound \eqref{eq:passcoh-parity-lower}; both outcomes of the parity grouping and all total numbers are retained. These recovery proofs require only the stipulated relative preparation convention, not free synchronization or additional modes. No passive optimum at finite positive coherent scaled resource or beyond the coherent subcritical regime is established. The asymptotically sharp Airy continuum reference and its physical grid recovery concern the sequential all-SSR coefficient only. Neither an exact finite-$\lambda$ optimizer, a rate on arbitrary simultaneous finite-angle paths, nor a passive realization of this coefficient is established; the limiting shape need only converge weakly as a scaled reference law. The correlated coefficient concerns arbitrary joint preparation and all SSR readout. It is not an entanglement resource monotone or a claim of finite-angle joint optimality. The bounds also do not concern reference return, repeated uses, loss, or the thermodynamic cost of preparing the relative convention.

\subsection{Reproducibility and literature scope}

The accompanying source distribution retains four earlier deterministic Python 3 standard-library diagnostics. The first checks exact sector/moment identities and rational midpoint-locked PNR/Helstrom equalities; the second independently checks general sector variance algebra and normalization of the entire double-excitation output. The third checks the sector phase-weight identity, same-reference convolution, rational Laplace and affinity bounds, and fixed-sector versus product comparisons. The fourth independently tests these identities using different rational phases, sparse tail supports, direct unordered pairs, and joint allocations. All rational arithmetic in these four diagnostics is exact; square-root upper enclosures used in the affinity diagnostics are rounded upward by integer arithmetic. These finite regressions are not substitutes for the analytic statements, which control all angles and states in the stated domains. The README gives commands, counts and reproducibility details. A fifth deterministic Python 3 standard-library diagnostic, \texttt{check\_t151\_b\_r01.py}, checks the exact sector identity against the unordered-pair expression, the uniform remainder, cap feasibility and colliding rounded indices, and illustrates affinity and physical-distance convergence on a two-atom recovery example. Its trigonometric calculations are numerical, not exact rational arithmetic or evidence of a uniform convergence rate. The general measure proof in Sec.~\ref{sec:finite-critical-variational} does not rely on those numerical values.

Two additional numerical diagnostics evaluate the sharp Airy
constant and the feasible single-shift affinity. The first, \texttt{check\_t151c\_r01.py} (NumPy/SciPy), computes
the actual squared translation difference, its mean and kinetic
normalization; the second, \texttt{check\_t151c\_r02.py} (mpmath), finds the phase maximum and Airy zero
independently and evaluates the positive overlap directly at high
precision. The finite quadratures are illustrations, not rigorous
enclosures or optimizations over changing measures. The all-law
converse and sharp limit are analytic in
Sec.~\ref{sec:airy-reference}.

The coherent sector identities, Gaussian atom and Poisson witnesses
are checked by the following numerical diagnostics (NumPy/SciPy):
\begin{itemize}
\item \texttt{check\_t151\_d\_r01.py}
\item \texttt{check\_t151\_d\_r02.py}
\end{itemize}
The first
renormalizes its truncated Poisson recurrence window after bounding
the omitted tail. The independent second uses unrenormalized
log-factorial masses, mixed sector matrices, a lifted purification,
histogram and dyadic checks, including stable $D/h$ calculations at
$h=10^{-180}$. The latter are finite diagnostics, not an asymptotic
path with fixed $h$. The finite supercritical witness includes its
exact vacuum-depletion factor. Neither numerical grid establishes the
global atom optimum or arbitrary-tail uniformity; the proof is analytic.

The passive coherent-reference section has two additional deterministic checks, \texttt{check\_t151\_e.py} (NumPy/SciPy) and \texttt{check\_t151\_e\_r02.py} (NumPy/SciPy/mpmath). The first evaluates the exact parity difference, the full two-output PNR distribution at finite count cutoffs with Poisson tail estimates, and representative Wigner-sector affinities via the tridiagonal count operator. The independent second checks normalized Wigner columns, the vacuum binomial law, the physical count operator and its moments with exact rational arithmetic in finite sectors. It also evaluates generic coherent overlaps at high precision, including extremely small nonzero angles, and independently computes both-output count arrays and parity. The finite grids, floating-point tails and high-precision evaluations are diagnostic checks only, not rigorous numerical enclosures or proofs of the uniform limits. The all-angle relative error and all-gap affinity arguments in Sec.~\ref{sec:passcoh} are analytic.

The cited optical sparse-pair and broad-reference mechanisms, invariant twirling, unrestricted discrimination formula and bounded-interval variance inequality are known. The primary-source comparisons above are targeted and do not establish exhaustive priority. The substantive distinction demonstrated here is that under separate means and invariant readout the independent reference must have \emph{diverging scaled mean} for full-coefficient recovery even if arbitrary tails are permitted, whereas the joint state has a finite exact coefficient threshold. The attained independent finite-critical variational formula and its strict separation from the joint coefficient at every finite positive cap refine that comparison at the coefficient level. Combining the subcritical passive receiver, uniform order and strict coefficient obstruction in one operational comparison avoids treating known state families as new inventions. The large-reference refinement uses the known mean-energy Airy constant \cite{summy1990,berry2012}; its model-specific contribution is the sharp extension to arbitrary reference probabilities and arbitrary optimizing phase-weighted signal subprobabilities, with the exact binary-coefficient normalization. This does not claim a new Airy uncertainty relation or exhaustive priority. For the coherent-reference passive result we use the known optical ingredients of coherent mixing and parity-sensitive counting \cite{banaszek1996,thekkadath2020,tyc2004}. The new mathematical distinction is their sharp leading mean-budget discrimination coefficient in the stated subcritical limit and the uniform obstruction to the literal two-number signal; we make no claim of novelty of the receiver ingredients or exhaustive priority.

\section{Conclusion}

With a separately budgeted optical reference, single-use binary phase discrimination exhibits distinct resource boundaries. The geometric-mean converse and explicit independent passive witness settle the uniform order and sharp subcritical coefficient. At finite positive scaled cap, the common-reference convolution yields an exact, attained variational limiting coefficient for independent inputs, strictly smaller than the arbitrary-joint coefficient at every finite scaled cap. A joint fixed-total state evades this convolution loss and saturates the exact critical limiting curve determined by a concave running maximum, reaching the unrestricted coefficient at a finite scaled cap. Independent products require diverging scaled mean to reach that same coefficient. After the finite-critical limit, their deficit from the joint benchmark is asymptotic to $B_*/\lambda^2$ with $B_*$ in \eqref{eq:airy-constants}. A mean-one Dirichlet Airy amplitude sets the sharp reference shape, and the full measure converse shows that changing mixtures of signal shifts cannot improve the leading prefactor. Thus initial independence matters at the numerical coefficient level even when it costs no leading order. A fixed coherent reference has a different scale: order $\sqrt{Eh}$ needs $\liminf h\sqrt R>0$, and full recovery is equivalent to $h\sqrt R\to\infty$. Its exact Gaussian-kernel critical coefficient has a unique limiting energy atom, while its subcritical coefficient is $2^{1/4}e^{-1/4}$ in units of $h\sqrt E\,R^{1/4}$. These coherent-reference crossover conclusions use the actual Poisson law and all invariant effects. In the subcritical regime alone, we additionally recover the sharp coefficient with a single passive $U(2)$ and two-output PNR using a rare coherent superposition and a tuned parity grouping. The same coefficient cannot be attained by any literal vacuum--Fock signal with passive readout, uniformly over the number gap and receiver setting. This is a leading-coefficient result, not a general passive or homodyne receiver equivalence. The contrast is obtained under mean-only constraints, common total-number SSR and a specified relative preparation convention; no exact finite-critical product optimizer, uniform simultaneous finite-angle expansion, passive critical optimum, coefficient for intermediate correlated preparation classes, or free phase calibration is inferred.

\section*{AI assistance}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}

%% file: finite-critical-variational.tex
\section{The exact finite-critical independent-product coefficient}
\label{sec:finite-critical-variational}

We determine the independent-product limit between the endpoint regimes
of Theorems~\ref{thm:all} and~\ref{thm:ind}. Fix $E>0$,
$h=\abs{\theta}\downarrow0$, and $hR(h)\to\lambda\in(0,\infty)$.
The two single physical modes are independently prepared, the same
input occurs under both hypotheses, and all bounded effects commuting
with total number are allowed. The specified relative preparation
convention remains granted; no additional system, label, calibration
data or postselection is supplied.

For finite positive Borel measures $P,M$ on $[0,\infty)$ define the
unsquared affinity
\begin{equation}
 {\cal A}(P,M)=\int\sqrt{\frac{\dd P}{\dd\sigma}
                         \frac{\dd M}{\dd\sigma}}\,\dd\sigma,
 \qquad \sigma=P+M .
 \label{eq:fcv-affinity}
\end{equation}
It is dominating-measure independent, reduces to the discrete
affinity in \eqref{eq:affinity}, and is bounded by
$\sqrt{P([0,\infty))M([0,\infty))}$.
Write $f\mu$ for the measure with density $f$ relative to $\mu$,
with $f$ from \eqref{eq:functions}, extended by zero at infinity.
Convolution denotes addition of nonnegative real coordinates.

\begin{theorem}[Finite-critical independent coefficient]
\label{thm:finite-critical-variational}
For fixed $E>0$ and every path $hR(h)\to\lambda\in(0,\infty)$,
\begin{align}
 \lim_{h\downarrow0}\frac{d_{E,R(h)}(\theta)}{\sqrt{Eh}}
 &= C_{\rm ind}(\lambda),\label{eq:fcv-limit}\\
 C_{\rm ind}(\lambda)
 &=\max_{\substack{Q\in{\cal P}([0,\infty)),\ \int x\,\dd Q(x)\le\lambda\\
 \mu\ge0\ {\rm on}\ (0,\infty),\ \mu((0,\infty))\le1}}
 {\cal A}\bigl(Q,Q*(f\mu)\bigr).
 \label{eq:fcv-maximum}
\end{align}
Here $\mathcal P$ denotes Borel probability measures and $\mu$ is a
finite Borel subprobability measure. The second affinity argument
is not normalized. The maximum exists and, at every finite $\lambda>0$,
\begin{equation}
 0<C_{\rm ind}(\lambda)<\sqrt{g(\lambda)}\le\sqrt K.
 \label{eq:fcv-strict}
\end{equation}
The comparison is with the arbitrary-joint coefficient of
Theorem~\ref{thm:joint}. The independent result concerns all-SSR
readout, not the passive subclass.
\end{theorem}

\subsection{Exact sector reduction with a uniform remainder}

For a pure product let $p_n,q_j$ be its local number laws (extended
by zero at negative indices) and use $w_{tn}=p_nq_{t-n}$ and the
notation in \eqref{eq:weights}. The unnormalized pre/post projected
vectors both have squared norm $S_t$ and overlap $O_t$.
Their projector difference has rank at most two, trace zero and
squared Hilbert--Schmidt norm $2(S_t^2-\abs{O_t}^2)$.
Its nonzero eigenvalues are opposite, so its half trace norm is
$D_t=\sqrt{S_t^2-\abs{O_t}^2}$ and
\begin{equation}
 D_t^2=4\sum_{n<m}w_{tn}w_{tm}\sin^2((m-n)\theta/2)
      =S_tF_t-\abs{Z_t}^2 .
 \label{eq:fcv-sector}
\end{equation}
The pair identity follows by expanding the squared overlap, and the
second equality by $F_t=2\operatorname{Re}Z_t$.
The identities include zero and collinear sector vectors.
Since $0\le D_t\le S_t$ and $\sum_t S_t=1$, $D_\theta=\sum_t D_t$
converges. Common pinching converges in trace norm (for positive
inputs by the sum of traces, and for Hermitian inputs by
decomposition). The positive spectral projection of the trace-zero
pinched difference is invariant and attains the half norm without
sector conditioning. Conjugation of the overlaps proves evenness
in $\theta$.

For mixed products independently purify the two local states in
mathematical auxiliary spaces with trivial $U(1)$ action, as in
Sec.~\ref{sec:sector}. Write their lifted vectors as
$\sum_n\ket n\otimes\alpha_n$ and $\sum_j\ket j\otimes\beta_j$,
where $\norm{\alpha_n}^2=p_n$ and $\norm{\beta_j}^2=q_j$.
Orthogonality of the physical number labels gives extended sector
weights exactly $p_nq_{t-n}$, regardless of auxiliary overlaps.
Partial trace commutes with pinching and phase and contracts the
Hermitian trace norm. Actual pure optical products with amplitudes
$\sqrt{p_n},\sqrt{q_j}$ reproduce the extended value, with unchanged
means (also by monotone bounded number truncations).
Thus restricting the supremum to pure products is exact, without
assuming that each pure member of an ensemble meets an averaged cap.
No auxiliary system is physically supplied.

For $X\ge Y\ge0$, $\sqrt X-\sqrt{X-Y}\le\sqrt Y$. Apply this to
\eqref{eq:fcv-sector}, then use the triangle inequality, Tonelli,
$\sum_jq_j=1$, and $\abs{1-e^{-ix}}\le\abs x$:
\begin{equation}
 \begin{split}
 0\le\sum_t\sqrt{S_tF_t}-D_\theta
 &\le\sum_t\abs{Z_t}\le\sum_n p_n\abs{1-e^{-in\theta}}\\
 &\le h\sum_n np_n\le Eh.
 \end{split}
 \label{eq:fcv-Z}
\end{equation}
Also $\sum_tF_t\le KEh$ by \eqref{eq:F}. No expansion at small
$nh$ or bound on higher moments has been used.

Define the scaled laws
\begin{equation}
 P_h=\sum_n p_n\delta_{hn},\qquad Q_h=\sum_j q_j\delta_{hj},
 \qquad\mu_h=\sum_{n\ge1}\frac{np_n}{E}\delta_{hn}.
 \label{eq:fcv-scaled}
\end{equation}
The means of $P_h,Q_h$ are at most $Eh,hR$, respectively, and
$\mu_h((0,\infty))\le1$. Set
\begin{equation}
 S_h=P_h*Q_h,\qquad M_h=Q_h*(f\mu_h).
 \label{eq:fcv-convolve}
\end{equation}
Their masses at $ht$ are $S_t$ and $F_t/(Eh)$, since
$v(n)=hn f(hn)$ for $n>0$ and $v(0)=0$. Hence
\begin{equation}
 0\le\mathcal A(S_h,M_h)-\frac{D_\theta}{\sqrt{Eh}}\le\sqrt{Eh}.
 \label{eq:fcv-uniform}
\end{equation}
The second measure has mass at most $K$, not necessarily one.
This uniform estimate preserves all sector coincidences, including
zero phase-weighted mass.

\subsection{Finite-measure affinity estimates}

Weak convergence means testing against all bounded continuous
functions, including one. For signed measures write
$\norm{\nu}_{\rm var}=\int\abs{\dd\nu}$ (twice $\TV$ for probability
differences). Subtract and add the intermediate affinity
$\mathcal A(P',M)$ on a common dominating measure; Cauchy--Schwarz
and $\abs{\sqrt a-\sqrt b}^2\le\abs{a-b}$ yield
\begin{equation}
 \begin{split}
 \abs{\mathcal A(P,M)-\mathcal A(P',M')}
 &\le\sqrt{M([0,\infty))\norm{P-P'}_{\rm var}}\\
 &\quad+\sqrt{P'([0,\infty))\norm{M-M'}_{\rm var}}.
 \end{split}
 \label{eq:fcv-var}
\end{equation}
This requires neither mutual absolute continuity nor density lower
bounds. Common Borel bijections preserve affinity by change of
Radon--Nikodym derivatives. A common Markov kernel $L$ satisfies
\begin{equation}
 \mathcal A(LP,LM)\ge\mathcal A(P,M).
 \label{eq:fcv-processing}
\end{equation}
Indeed lift $\sigma=P+M$ to the joint measure
$\sigma(\dd x)L(x,\dd y)$. The output densities are conditional
expectations of the input densities; conditional Cauchy--Schwarz
bounds the conditional expectation of the geometric mean by
the geometric mean of the conditional expectations. Integration gives
\eqref{eq:fcv-processing}, also for finite masses by normalizing
$\sigma$ first and multiplying back (the zero case is trivial).
This applies in particular to common additive convolution.

For joint weak upper semicontinuity, including singular laws, use
\begin{equation}
 \mathcal A(P,M)=
 \inf_{\substack{r\in C_b([0,\infty))\\0<\inf r\le\sup r<\infty}}
 \frac12\left(\int r\,\dd P+\int r^{-1}\,\dd M\right).
 \label{eq:fcv-inf}
\end{equation}
Arithmetic--geometric mean gives one inequality.
Conversely, with densities $p,m$ relative to $\sigma=P+M$,
minimize pointwise over $[1/N,N]$ by clipping $\sqrt{m/p}$,
taking $r=N$ for $p=0<m$ and $r=1/N$ for $m=0<p$.
The clipped minimum decreases to $\sqrt{pm}$ and is bounded by
$(p+m)/2$, so dominated convergence applies.
For fixed $N$, approximate the clipped measurable function in
$L^1(\sigma)$ by continuous functions clipped to the same interval:
finite Borel regularity on the half-line gives continuous
approximations to indicator functions using closed/open approximation
and then to simple functions. Inversion is Lipschitz on the clipped
interval. This proves \eqref{eq:fcv-inf}, including mutually singular
parts. Its right side is an infimum of jointly continuous
functionals of weak finite measures, hence is upper semicontinuous.
Weak lower semicontinuity is not asserted: a small displacement of
an atom can destroy its overlap completely.

Convolution is weakly continuous for finite positive measures
converging weakly with their masses. Tightness and bounded masses
reduce tests of the sum to compact rectangles, on which continuous
functions can be uniformly approximated by finite sums of products
of coordinate functions. Bounded tests on the complement are
controlled by tightness. Equivalently product measures converge
weakly and addition is continuous.

\subsection{Upper bound and attainment}

Take any sequence on the specified cap path and near-optimal pure
products within $o(\sqrt{Eh})$ of the supremum. The normalized
objective is bounded by $\sqrt K$. Along a subsequence realizing
its limsup, $P_h\Rightarrow\delta_0$ by Markov. By tightness
$Q_h\Rightarrow Q$ along a further subsequence, with probability
limit $Q$. Testing $x\wedge L$ and then letting $L\uparrow\infty$
gives $\int x\,\dd Q\le\lambda$; convergence of untruncated means
is not assumed.

The $\mu_h$ need not be tight on $(0,\infty)$. Extend them to the
compact space $[0,\infty]$, take a weak limit $\bar\mu$ of mass at
most one, and restrict $\mu=\bar\mu|_{(0,\infty)}$. Since
\begin{equation}
 0\le f(u)\le\min\{u,4/u\},\qquad u>0,
 \label{eq:fcv-tail}
\end{equation}
for every bounded continuous test $\varphi$ on $[0,\infty)$
the product $f\varphi$ extends continuously by zero at both
compactification endpoints. Thus $f\mu_h\Rightarrow f\mu$ with
convergence of masses. Energy escaping to either endpoint contributes
no extra phase-weighted term. Convolution gives $S_h\Rightarrow Q$
and $M_h\Rightarrow Q*(f\mu)$. Upper semicontinuity and
\eqref{eq:fcv-uniform} give the limsup at most the supremum in
\eqref{eq:fcv-maximum}.

Exactly the same compactification applied directly to a continuum
maximizing sequence gives a feasible pair whose objective is
at least its limsup, hence the supremum is attained. Endpoint
mass of $\bar\mu$ can be removed because $f$ kills it. This does not
assume compactness of the original open-half-line energy domain.
For positivity take $u=\min\{\lambda,1\}>0$,
$Q=(\delta_0+\delta_u)/2$ and $\mu=\delta_u$; mean $u/2\le\lambda$
and affinity $\sqrt{f(u)}/2>0$. Any maximizing $\mu$ must therefore
have unit mass and assign no mass to the zeros of $f$: otherwise
remove ineffective mass and scale the remaining measure to one,
strictly increasing affinity by square-root homogeneity.
This is a necessary condition, not an explicit optimizer or
support-size theorem.

\subsection{Lower bound: recovery on physical integer grids}
\label{sec:fcv-recovery}

Weak convergence of rounded singular measures is not sufficient
for the reverse bound. Fix any feasible $Q,\mu$ and
$\varepsilon>0$. If their objective is zero the lower bound is
immediate. Otherwise approximate by a smooth compact reference
density and finitely many energy-weight atoms, with fixed strict
reference mean slack, as follows.

\paragraph{Common dilation.}
For $0<a<1$ let $T_a(x)=ax$, and set
$Q^a=T_{a\#}Q$, $\mu^a=T_{a\#}\mu$ ($\#$ denotes pushforward).
The reference mean is at most $a\lambda<\lambda$.
Common dilation preserves affinity and commutes with addition:
\[
 \mathcal A\bigl(Q^a,T_{a\#}(Q*(f\mu))\bigr)
 =\mathcal A(Q,Q*(f\mu)).
\]
Since convolution by a probability contracts variation,
\begin{equation}
 \norm{Q^a*(f\mu^a)-T_{a\#}(Q*(f\mu))}_{\rm var}
 \le\int\abs{f(au)-f(u)}\,\dd\mu(u)\longrightarrow0
 \label{eq:fcv-dilation}
\end{equation}
as $a\uparrow1$, by bounded convergence.
Equation~\eqref{eq:fcv-var} bounds the affinity loss.
The comparison is made after the common dilation, not by supposing
variation convergence of $Q^a$ to a potentially singular $Q$.
Fix $a$ close enough to one and write
$\delta=\lambda-\int x\,\dd Q^a>0$.

\paragraph{Reference cutoff and smoothing.}
Move the mass of $Q^a$ above $L$ to an atom at zero, giving $Q^c$.
Its mean cannot increase and
$\norm{Q^c-Q^a}_{\rm var}\le2Q^a((L,\infty))\to0$.
The convolved-measure variation difference is at most
$K\norm{Q^c-Q^a}_{\rm var}$; hence the affinity loss tends to zero
by \eqref{eq:fcv-var}. Fix a sufficiently large $L$.
Choose a nonnegative smooth probability density $\kappa$ with compact
support in $(0,\eta)$, $0<\eta<\delta/2$.
The reference $Q^s=Q^c*\kappa$ has a smooth compactly supported
density $\rho$ on the real line (zero at negative coordinates),
of integral one and mean at most $\lambda-\delta/2$.
By associativity $Q^s*(f\mu^a)=(Q^c*(f\mu^a))*\kappa$.
Equation~\eqref{eq:fcv-processing} shows that smoothing both
measures by the common kernel cannot decrease affinity.
It uses only some strict slack. This is mathematical regularization
of admissible number laws, not a physical noise source, extra
mode or phase calibration operation.

\paragraph{Truncation and atomization of energy weights.}
Restrict $\mu^a$ to $[\alpha,B]\subset(0,\infty)$.
The discarded $f$-weighted mass is at most $\max\{\alpha,4/B\}$
by \eqref{eq:fcv-tail} and the subprobability bound. This bounds the
variation loss after reference convolution as well.
Partition the retained interval into cells of mesh at most
$\gamma$; choose a representative $u_i>0$ of each nonempty cell
with mass $m_i>0$. Put $\mu^f=\sum_i m_i\delta_{u_i}$, so
$\sum_i m_i\le1$. With real-line densities, the remaining error
is bounded by
\begin{align}
 &\norm{\rho*(f\mu^a|_{[\alpha,B]})
    -\sum_i m_i f(u_i)\rho(\,\cdot-u_i)}_1 \notag\\
 &\qquad\le
 \sup_{\substack{u,v\in[\alpha,B]\\\abs{u-v}\le\gamma}}
      \abs{f(u)-f(v)}
 +K\sup_{\abs d\le\gamma}\norm{\rho(\,\cdot-d)-\rho}_1 .
 \label{eq:fcv-atom}
\end{align}
This follows by subtracting the translated densities inside
each cell, integrating against its mass, and using the triangle
inequality. Both terms vanish by continuity on the retained
compact interval and $L^1$ translation continuity. By
\eqref{eq:fcv-var}, the fixed choices in the stated order can
be made so that the final pair $(Q^s,\mu^f)$ has mean strictly
below $\lambda$ and affinity at least
$\mathcal A(Q,Q*(f\mu))-\varepsilon$.
Atomization is performed \emph{after} smoothing the reference:
variation convergence of this step would not generally hold
for a singular reference.

\paragraph{Physical grid and exact caps.}
For sufficiently small $h$ put
\begin{equation}
 q_j^{(h)}=\int_{jh}^{(j+1)h}\rho(x)\,\dd x,\qquad
 n_i(h)=\lfloor u_i/h\rfloor\ge1.
 \label{eq:fcv-floor}
\end{equation}
The $q_j^{(h)}$, $j\ge0$, sum to one, and floor rounding gives
$h\sum_j j q_j^{(h)}\le\int x\rho(x)\,\dd x<\lambda$.
The strict fixed slack and $hR(h)\to\lambda$ ensure the exact
reference cap eventually, including approaches from below.
Set
\begin{equation}
 p_n^{(h)}=\sum_{i:n_i(h)=n}\frac{E m_i}{n}\quad(n\ge1),
 \qquad p_0^{(h)}=1-\sum_{n\ge1}p_n^{(h)} .
 \label{eq:fcv-physical}
\end{equation}
Coincident rounded indices are merged by addition.
For $h<\min_i u_i/2$, $n_i\ge u_i/(2h)$ implies
$1-p_0^{(h)}\le2Eh/\min_i u_i=O(h)$, so this is a probability
law eventually. Its mean is exactly $E\sum_i m_i\le E$;
the energy law in \eqref{eq:fcv-scaled} is exactly
$\mu_h=\sum_i m_i\delta_{hn_i(h)}$, even in the presence of
collisions. Both local laws have finite support at each $h$.
Prepare the actual optical product
\[
 \left(\sum_n\sqrt{p_n^{(h)}}\ket n_A\right)
 \otimes
 \left(\sum_j\sqrt{q_j^{(h)}}\ket j_B\right).
\]
These real amplitudes are permitted by the granted relative
convention. The receiver uses the direct sum of positive sector
spectral projections of the known binary difference, allowed by
the all-SSR contract. All outcomes, including uninformative totals,
are retained.

\paragraph{Aligned cell embedding.}
For a grid measure $L_h=\sum_j l_j\delta_{jh}$ write
$\mathcal H_h L_h$ for the measure with density $l_j/h$ on
$[jh,(j+1)h)$. This linear embedding preserves variation of
signed grid measures, and for nonnegative measures on the
same grid it preserves affinity exactly:
\begin{equation}
 \mathcal A(\mathcal H_h L_h,\mathcal H_h N_h)
 =\sum_j\sqrt{l_j b_j}
 =\mathcal A(L_h,N_h),\qquad N_h=\sum_j b_j\delta_{jh}.
 \label{eq:fcv-cell}
\end{equation}
The histogram density $\rho_h$ of $Q_h$ converges to $\rho$ in
$L^1(\mathbb R)$: by uniform continuity of $\rho$ the cell
averaging error is bounded by its modulus at scale $h$, and
compact support confines nonzero cells to a fixed bounded
interval for small $h$. Integer grid translations commute
exactly with embedding. The density of $\mathcal H_h M_h$ is
therefore
\begin{equation}
 \sum_i m_i f(hn_i)\rho_h(\,\cdot-hn_i)
 \longrightarrow\sum_i m_i f(u_i)\rho(\,\cdot-u_i)
 \quad\text{in }L^1 .
 \label{eq:fcv-hist-M}
\end{equation}
For each atom use $hn_i\to u_i$, continuity of $f$,
$\rho_h\to\rho$ in $L^1$, and $L^1$ translation continuity;
the sum is finite and includes coincident indices.
For the ordinary total law, convolution contraction gives
\begin{equation}
 \norm{S_h-Q_h}_{\rm var}
 \le\norm{P_h-\delta_0}_{\rm var}
 =2(1-p_0^{(h)})=O(h).
 \label{eq:fcv-hist-S}
\end{equation}
Thus $\mathcal H_h S_h\to Q^s$ in variation as well.
Equations~\eqref{eq:fcv-var} and \eqref{eq:fcv-cell}--\eqref{eq:fcv-hist-S}
give actual affinity convergence
\[
 \mathcal A(S_h,M_h)\longrightarrow\mathcal A(Q^s,Q^s*(f\mu^f)).
\]
The uniform remainder \eqref{eq:fcv-uniform} vanishes.
All approximation parameters were fixed before letting $h$ tend
to zero; no diagonal choice or rate of convergence of $hR(h)$ is
required. The liminf is at least the initial feasible affinity
minus $\varepsilon$. Let $\varepsilon\downarrow0$ and maximize
over the initial pair. This establishes the reverse inequality,
completing \eqref{eq:fcv-limit}--\eqref{eq:fcv-maximum}.

\subsection{Strict independent-versus-joint comparison}

For any fixed finite $\Lambda>\lambda$, choose $k,b,\tau,h_0$
as in \eqref{eq:tau}. Eventually $hR\le\Lambda$ and $h\le h_0$,
so Theorem~\ref{thm:ind} and \eqref{eq:fcv-limit} give
\begin{equation}
 C_{\rm ind}(\lambda)\le\sqrt K\sqrt{1-\tau^2}<\sqrt K.
 \label{eq:fcv-deficit}
\end{equation}
This is an explicit finite-cap deficit, but below $s_*$ the
joint coefficient is itself smaller than $\sqrt K$.

Recall from Sec.~\ref{sec:joint} that $g$ is concave and
nondecreasing, strictly increasing and strictly concave up
to $s_*$, and constant thereafter. Indeed
\[
 f''(s)=\frac{2}{s^3}
 [s^2\cos s-2s\sin s+2(1-\cos s)],
\]
whose bracket vanishes at zero and has derivative $-s^2\sin s<0$
for $0<s\le s_*<\pi$. The flat continuation matches
$f'(s_*)=0$.
Let $M=Q*(f\mu)$ for a feasible pair. It has no atom at zero
because $u>0$ in the convolution. Weighted Cauchy--Schwarz
on $x>0$, where $g(x)>0$, gives
\begin{equation}
 \mathcal A(Q,M)^2
 \le\left(\int g(x)\,\dd Q(x)\right)
    \left(\int_{x>0}\frac{\dd M(x)}{g(x)}\right).
 \label{eq:fcv-weighted}
\end{equation}
The reciprocal-weight integral is finite without a cutoff:
Tonelli expresses it as
$\int\int f(u)/g(y+u)\,\dd Q(y)\,\dd\mu(u)\le1$, since
$f(u)\le g(u)\le g(y+u)$ and $\mu((0,\infty))\le1$.
Any atom of $Q$ at zero contributes neither to affinity nor
to the first factor. Jensen and the mean cap then give
\begin{equation}
 \mathcal A(Q,M)^2\le\int g(x)\,\dd Q(x)
 \le g\left(\int x\,\dd Q\right)\le g(\lambda).
 \label{eq:fcv-Jensen}
\end{equation}
If $0<\lambda<s_*$, equality at $g(\lambda)$ forces
$Q=\delta_\lambda$: the tangent line at $\lambda$ has positive
slope and strictly majorizes $g$ at every other point, including
the plateau. Equality therefore requires mean $\lambda$ and
concentration there. At $\lambda=s_*$ equality forces $Q$
supported on $[s_*,\infty)$, and the mean cap again forces
$Q=\delta_{s_*}$. In both cases convolution displaces all mass
strictly to the right of the reference point, so its affinity
with $Q$ is zero. This contradicts positivity if the value
were the attained maximum. This rules out equality in the
whole chain, regardless of the proportionality condition for
the weighted Cauchy--Schwarz step. It does not invoke strict
concavity on the plateau.

For $\lambda>s_*$ one also has a direct strictness proof
independent of \eqref{eq:fcv-deficit}. Equality at $\sqrt K$ in
$\mathcal A(Q,M)\le\sqrt{M([0,\infty))}\le\sqrt K$ would force
$\mu=\delta_{s_*}$ by unit mass and the unique global maximum of
$f$ (Sec.~\ref{sec:upper}). Equality in Cauchy--Schwarz forces
$M=KQ$, or $Q=Q*\delta_{s_*}$. Taking the Laplace transform
at argument one gives a strictly positive number equal to
itself times $e^{-s_*}<1$, impossible. Attainment upgrades
exclusion of equality to a strict bound on the maximum,
not just a pointwise inequality. This completes
\eqref{eq:fcv-strict}.

The comparator is the imbalanced pure fixed-total witness
in \eqref{eq:joint-witness}, with exact cap feasibility and
squared distance divided by $Eh$ equal to $(1-E/N)f(Nh)$,
not a rare balanced NOON mixture. The independent coefficient
is determined by the attained variational maximum, but no
explicit optimizing law, support size, elementary expression,
uniform convergence rate, passive receiver optimum, or
separably correlated coefficient follows. All prior endpoint
and finite-cap results retain their original hypotheses.

%% file: airy-reference.tex
\section{Sharp large-scaled-mean deficit and the Airy reference}
\label{sec:airy-reference}

The finite-critical variational formula permits a quantitative
comparison even when the scaled reference cap is large. Throughout
this section fix $E>0$ and keep the two independently prepared physical
modes, separate mean caps, specified relative preparation convention,
same input under both hypotheses, and all total-number-invariant
effects of Sec.~\ref{sec:sector}. First take $h=\abs\theta\downarrow0$
with $hR(h)\to\lambda\in(0,\infty)$, as in
Theorem~\ref{thm:finite-critical-variational}; only subsequently let
$\lambda\to\infty$. In this order the arbitrary-joint coefficient
is exactly $\sqrt K$ once $\lambda\ge s_*$, by
Theorem~\ref{thm:joint}. We retain $s_*=2x_*$ and
$K=2c_*=f(s_*)$ from \eqref{eq:constants}--\eqref{eq:functions},
not the maximum of $\sin^2 x/x$ alone.
The already established bound \eqref{eq:fcv-deficit}, on taking
$\Lambda\downarrow\lambda$ in \eqref{eq:tau}, implies a nonsharp
$\Omega(\lambda^{-2})$ deficit: for large $\lambda$,
$\tau\sim e^{-1}/(16\lambda)$.
Here we obtain the matching achievable deficit and the sharp
constant for the full variational maximum.

Let $a_{\rm A}>0$ be the magnitude of the negative zero of the Airy
function $\operatorname{Ai}$ closest to zero (not a zero of its
derivative), and set
\begin{equation}
 T_* = \frac{4a_{\rm A}^3}{27},\qquad
 B_* = \frac{\sqrt K\,s_*^2T_*}{2}
     = \frac{2\sqrt K\,s_*^2a_{\rm A}^3}{27}.
 \label{eq:airy-constants}
\end{equation}
The mean-constrained Airy kinetic constant $T_*$ is familiar from
number--phase optimization \cite{summy1990,berry2012}; the new
issue here is the actual phase-weighted mixture of shifts in
\eqref{eq:fcv-maximum}.

\begin{theorem}[Sharp sequential large-reference coefficient deficit]
\label{thm:airy-reference}
For the full independent all-SSR coefficient
$C_{\rm ind}(\lambda)$ in \eqref{eq:fcv-maximum},
\begin{equation}
 \lim_{\lambda\to\infty}\lambda^2
       \bigl[\sqrt K-C_{\rm ind}(\lambda)\bigr]=B_* .
 \label{eq:airy-main}
\end{equation}
In particular,
\begin{align}
 1-\frac{C_{\rm ind}(\lambda)}{\sqrt K}
 &\sim \frac{s_*^2T_*}{2\lambda^2},\
 K-C_{\rm ind}(\lambda)^2
 &\sim \frac{K s_*^2 T_*}{\lambda^2}.
 \label{eq:airy-equivalent}
\end{align}
The converse includes arbitrary changing Borel reference probabilities
with mean at most $\lambda$ and arbitrary changing signal-energy
subprobabilities, without any absolute-continuity or higher-moment
assumption. An asymptotically sharp continuum witness has a single
energy atom at $s_*$ and the squared, suitably dilated Dirichlet Airy
amplitude as reference density. This is not a formula for an exact
finite-$\lambda$ maximizing pair.
\end{theorem}

In the normalization of \eqref{eq:distance}, this is an
unsquared half-distance coefficient deficit, not an error-probability
deficit. Written in terms of the optical problem, for each fixed
$\lambda$ choose any cap path $R_\lambda(h)$ with
$hR_\lambda(h)\to\lambda$. Then
\[
 \lim_{\lambda\to\infty}\lambda^2
 \left[\sqrt K-\lim_{h\downarrow0}
 \frac{d_{E,R_\lambda(h)}(\theta)}{\sqrt{Eh}}\right]=B_* .
\]
No interchange or uniformity of these two limits is presumed.

\subsection{Normalization and control of changing signal laws}

For a feasible pair $(Q,\mu)$ in \eqref{eq:fcv-maximum}, put
$m=\int f\,\dd\mu\in[0,K]$ and denote its deficit by
$\Delta=\sqrt K-\mathcal A(Q,Q*(f\mu))$.
When $m=0$, the deficit equals $\sqrt K$.
Otherwise $\nu=f\mu/m$ is a probability on $(0,\infty)$,
and we write $A=\mathcal A(Q,Q*\nu)\in[0,1]$.
Affinity is unsquared, as in \eqref{eq:fcv-affinity}; convolution
by a probability preserves mass. Its homogeneity gives exactly
\begin{equation}
 \Delta=(\sqrt K-\sqrt m)+\sqrt m(1-A).
 \label{eq:airy-decompose}
\end{equation}
Both terms are nonnegative. In particular
$K-m\le2\sqrt K\,\Delta$. Normalizing the second argument
without this separate mass cost would change the optimization.

From the unique global maximum at $s_*$ and the two endpoint
limits of $f$ (Sec.~\ref{sec:upper}), for each $\delta>0$ the
complement of $U_\delta=\{u>0:\abs{u-s_*}<\delta\}$ has
a strictly positive gap
$\gamma_\delta=K-\sup_{u\notin U_\delta}f(u)>0$.
Indeed $f'(u)=2[u\sin u-(1-\cos u)]/u^2$ and
$f''(s_*)=2\cos(s_*)/s_*<0$ since $s_*>\pi/2$
(the derivative bracket is positive at $\pi/2$).
Taylor's theorem near $s_*$ and the strict global gap away
from it give a constant $c>0$ such that
\begin{equation}
 K-f(u)\ge c\min\{(u-s_*)^2,1\}\quad(u>0).
 \label{eq:airy-gap}
\end{equation}
The unused energy and phase-weight costs obey
\begin{equation}
 K-m=K[1-\mu((0,\infty))]
         +\int(K-f(u))\,\dd\mu(u).
 \label{eq:airy-mass}
\end{equation}
Consequently $1-\mu((0,\infty))\le(K-m)/K$ and
$\mu(U_\delta^c)\le(K-m)/\gamma_\delta$.
For any sequence with $\Delta=O(\lambda^{-2})$,
$m\to K$ and both quantities, as well as
$\int\min\{(u-s_*)^2,1\}\,\dd\mu$, are $O(\lambda^{-2})$.
The same truncated spread bound holds for $\nu$, since $f/m$
is bounded uniformly once $m$ is near $K$.

Weak concentration alone does not control the drift of a changing
mixture. Here the special phase weight satisfies
$uf(u)=4\sin^2(u/2)\le4$, giving the exact estimate
\begin{equation}
 \int_{U_\delta^c}u\,\dd\nu(u)
 \le \frac4m\,\mu(U_\delta^c).
 \label{eq:airy-tail}
\end{equation}
In particular every such $\nu$ has finite first moment at most
$4/m$, even if $\mu$ has infinite mean.
As $m\to K$, $\nu(U_\delta^c)\le(K/m)\mu(U_\delta^c)\to0$,
so $\nu\Rightarrow\delta_{s_*}$ and
$\int u\,\dd\nu\to s_*$: on $U_\delta$ the difference from
$s_*$ is at most $\delta$, and on its complement the integral of
$\abs{u-s_*}$ is bounded by \eqref{eq:airy-tail} plus
$s_*\nu(U_\delta^c)$. Taking $\delta\downarrow0$ proves the
claim. For any fixed bounded neighborhood of $s_*$ the
complementary first moment tends to zero. This excludes an
unaccounted drift even from extremely distant rare shifts.

\subsection{A half-line mean-constrained kinetic minimum}

\begin{lemma}[Dirichlet Airy minimum]
\label{lem:airy-kinetic}
Among nonnegative $\psi\in H^1(\mathbb R)$ vanishing almost
everywhere on $(-\infty,0)$, with $\norm\psi_2=1$ and
$\int_0^\infty x\psi(x)^2\,\dd x\le1$,
\begin{equation}
 \min\int_{\mathbb R}\abs{\psi'(x)}^2\,\dd x=T_* .
 \label{eq:airy-kinetic}
\end{equation}
The nonnegative minimizer is unique and has mean one. Writing
$k_*=2a_{\rm A}/3$, it is
\begin{equation}
 \psi_*(x)=
 \begin{cases}
 \dfrac{\sqrt{k_*}}{\abs{\operatorname{Ai}'(-a_{\rm A})}}
       \operatorname{Ai}(k_*x-a_{\rm A}), & x\ge0,\\
 0, & x<0 .
 \end{cases}
 \label{eq:airy-profile}
\end{equation}
\end{lemma}
\begin{proof}
Full-line $H^1$ functions have locally absolutely continuous
representatives in one dimension. Vanishing on the negative
half-line therefore forces the trace at zero to vanish, and their
restrictions to $(0,\infty)$ are in $H^1_0(0,\infty)$.
For $b>0$, define $w_b(x)=\operatorname{Ai}(b^{1/3}x-a_{\rm A})$
for $x\ge0$. It vanishes at zero, is positive for $x>0$,
decays at infinity and solves
$-w_b''+bxw_b=a_{\rm A}b^{2/3}w_b$.
For real $z\in C_c^\infty(0,\infty)$, expansion and integration
by parts (substitute $z=w_b(z/w_b)$) give
\[
 \int_0^\infty (\abs{z'}^2+bxz^2-a_{\rm A}b^{2/3}z^2)\,\dd x
 =\int_0^\infty w_b^2\abs{(z/w_b)'}^2\,\dd x\ge0.
\]
The lower form inequality extends to $H^1_0$ functions with finite
$\int xz^2$: multiply by smooth cutoffs equal to one up to $N$
and zero beyond $2N$, with derivative $O(1/N)$.
The $H^1$ and weighted $L^2$ errors vanish by tail integrability.
For each cutoff, approximate on a bounded interval by compact
smooth Dirichlet tests in $H^1$; the bounded weight there gives
weighted convergence as well. For a normalized admissible
$\psi$, the inequality yields
\[
 \int\abs{\psi'}^2\ge a_{\rm A}b^{2/3}-b .
\]
Maximization over positive $b$ gives $b_*=(2a_{\rm A}/3)^3$,
and the lower bound $4a_{\rm A}^3/27$.

For equality let $\psi_b$ be the normalized positive $w_b$,
extended by zero. This extension lies in $H^1(\mathbb R)$
because $w_b(0)=0$; its weak first derivative has no boundary
delta. Its norm is fixed explicitly by the Airy identity
$(z\operatorname{Ai}(z)^2-\operatorname{Ai}'(z)^2)'
=\operatorname{Ai}(z)^2$ and decay at infinity, so
$\int_{-a_{\rm A}}^\infty\operatorname{Ai}(z)^2\,\dd z
=\operatorname{Ai}'(-a_{\rm A})^2$.
Write $T_b=\int\abs{\psi_b'}^2$ and
$X_b=\int_0^\infty x\psi_b^2$.
Multiplying the equation by $\psi_b$ and integrating gives
$T_b+bX_b=a_{\rm A}b^{2/3}$, saturating the form minimum.
The normalized dilates $\sqrt t\,\psi_b(t\,\cdot)$
have form energy $t^2T_b+bX_b/t$, minimized at $t=1$ by the
same ground-state inequality. Differentiation gives $2T_b=bX_b$,
and thus
\[
 X_b=\frac{2a_{\rm A}}{3b^{1/3}},\qquad
 T_b=\frac{a_{\rm A}b^{2/3}}3.
\]
At $b=b_*$ the mean equals one and $T_b=T_*$, proving
attainment by \eqref{eq:airy-profile}.
Equality in the kinetic lower bound requires mean one and
attainment of the bottom of the linear-potential Dirichlet form.
Form variations give its weak eigen-equation, hence the usual
second-order ODE on the interior; decay excludes the growing
Airy solution and the Dirichlet condition selects $w_{b_*}$.
Normalization and nonnegativity give uniqueness.
\end{proof}

\subsection{Achievability in the actual affinity}

Take $\mu=\delta_{s_*}$ and
$Q_\lambda(\dd x)=\lambda^{-1}\psi_*(x/\lambda)^2\,\dd x$
on the nonnegative half-line. It has mass one and mean exactly
$\lambda$ by Lemma~\ref{lem:airy-kinetic}, and $f\mu=K\delta_{s_*}$.
For $d=s_*/\lambda$, the actual deficit of this pair is, using
the full-line zero extension,
\begin{align}
 \Delta_*(\lambda)
 &=\sqrt K\left[1-\int_{\mathbb R}
       \psi_*(x)\psi_*(x-d)\,\dd x\right]\notag\\
 &=\frac{\sqrt K}{2}\norm{\psi_*(\cdot-d)-\psi_*}_2^2.
 \label{eq:airy-translation}
\end{align}
This is an identity, since both amplitudes have unit norm; it is
not a surrogate for affinity. For any $\psi\in H^1(\mathbb R)$,
$(\psi(\cdot-d)-\psi)/d\to-\psi'$ strongly in $L^2$:
write the quotient as $-\int_0^1\psi'(\cdot-td)\,\dd t$
using the absolutely continuous representative, and use strong
translation continuity of $L^2$. Therefore
$\lambda^2\Delta_*(\lambda)\to\sqrt K s_*^2T_*/2=B_*$.
Maximizing the affinity can only reduce the deficit, so this
gives the required limsup in \eqref{eq:airy-main}.

This continuum pair is a witness for the actual optical coefficient,
not an extra reference mode. For each \emph{fixed} finite
$\lambda$, apply the recovery of Sec.~\ref{sec:fcv-recovery}:
first jointly dilate the reference and signal energy atom by
a factor below one to produce strict reference mean slack, using
\eqref{eq:fcv-dilation} to control the change of phase weight in
variation. Cut off the reference tail, move its discarded mass
to zero, and positively smooth with support sufficiently small
to retain slack. Common convolution cannot decrease affinity;
the variation bounds control cutoff and dilation. Use the atom
(or the finite atomization in \eqref{eq:fcv-atom}) and then fix
all approximation parameters before letting $h\downarrow0$.
In the physical grid construction \eqref{eq:fcv-floor}--%
\eqref{eq:fcv-physical}, the reference is the histogram number
law, the signal has rare occupations at floor-rounded atom
indices with probabilities $Em_i/n_i$ and a vacuum remainder.
It respects the exact separate means, including paths with
$hR(h)<\lambda$ eventually, because of the fixed reference slack.
The aligned-cell identity \eqref{eq:fcv-cell} and variation
convergence \eqref{eq:fcv-hist-M}--\eqref{eq:fcv-hist-S},
together with \eqref{eq:fcv-uniform}, give convergence of the
physical normalized distance to the approximating affinity.
The pure optical amplitudes are the square roots of those laws;
the readout is the direct sum of invariant sector Helstrom
effects, with all sectors counted. The approximating affinity
can be made arbitrarily close from below to the witness value
at that fixed $\lambda$, by taking the approximation tolerance
to zero after the inner limit. Hence using mean exactly
$\lambda$ in the continuum witness is legitimate.
There is no uniform estimate here for a jointly diverging
$\lambda$ and vanishing $h$.

\subsection{Sharp converse for arbitrary laws: shift limit}

Consider any sequence $\lambda_j\to\infty$ of feasible pairs
$(Q_j,\mu_j)$, with deficits $\Delta_j$.
If $\liminf_j\lambda_j^2\Delta_j=\infty$, the desired lower
bound is automatic. Otherwise pass to a subsequence realizing
its finite liminf, on which $\lambda_j^2\Delta_j$ is bounded.
Put $\epsilon_j=1/\lambda_j$ and use $m_j,\nu_j,A_j$ as above.
Eventually $m_j>0$, $m_j\to K$ and $1-A_j=O(\epsilon_j^2)$
by \eqref{eq:airy-decompose}.
Let $P_j$ be the pushforward of $Q_j$ by $x\mapsto\epsilon_j x$
and let $B_j=P_j*[(u\mapsto\epsilon_j u)_\#\nu_j]$.
Both are probabilities on $\mathbb R$ supported in $[0,\infty)$;
common dilation preserves affinity so
$A_j=\mathcal A(P_j,B_j)$. The mean of $P_j$ is at most one,
giving tightness by Markov. Take a further subsequence on which
\[
 P_j\Rightarrow P,\qquad
 L=\lim_j(1-A_j)/\epsilon_j^2<\infty .
\]
The weak probability limit $P$ remains on the half-line with
mean at most one (test $\min\{x,M\}$ on the half-line and
then let $M\uparrow\infty$). No convergence of untruncated
means has been assumed. For probabilities, the factorization
of the difference of densities into the sum and difference
of square roots and Cauchy--Schwarz give
$\TV(P_j,B_j)\le\sqrt{1-A_j^2}$, just as in
\eqref{eq:tv-aff}. Thus $B_j\Rightarrow P$ as well.

For every real $\varphi\in C_c^\infty(\mathbb R)$ the
fundamental theorem of calculus gives
\begin{align}
 \frac1{\epsilon_j}\int\varphi\,\dd(B_j-P_j)
 &=\iint u\int_0^1\varphi'(x+t\epsilon_j u)\,\dd t\,
                       \dd P_j(x)\,\dd\nu_j(u)\notag\\
 &\longrightarrow s_*\int\varphi'\,\dd P .
 \label{eq:airy-shift}
\end{align}
Indeed Fubini is valid by the bounded derivative and finite
first moment of $\nu_j$. Restrict $u$ first to a fixed bounded
neighborhood of $s_*$, where the derivative differs from
$\varphi'(x)$ by a uniformly vanishing modulus of continuity,
independently of $x$. The error on its complement is at most
$2\norm{\varphi'}_\infty$ times the complementary first moment,
which vanishes by \eqref{eq:airy-tail}.
The remaining integral factors as
$(\int u\,\dd\nu_j)(\int\varphi'\,\dd P_j)$;
its limit is the stated one. In distribution notation
the limit of $(B_j-P_j)/\epsilon_j$ is $-s_*P'$,
with no initial density or derivative assumed of $P_j$.

For $\sigma_j=P_j+B_j$ write $p_j=\dd P_j/\dd\sigma_j$ and
$b_j=\dd B_j/\dd\sigma_j$. Factorization and Cauchy--Schwarz
give the precise affinity bound
\begin{align*}
 \abs{\int\varphi\,\dd(B_j-P_j)}^2
 &\le\int(\sqrt{b_j}-\sqrt{p_j})^2\,\dd\sigma_j
         \int\varphi^2(\sqrt{b_j}+\sqrt{p_j})^2\,\dd\sigma_j\\
 &\le 2(1-A_j)\,2\int\varphi^2\,\dd(P_j+B_j).
\end{align*}
The first factor of two is exact by the unit masses and
unsquared affinity; the second uses the square of a sum
bounded by twice the sum of squares. Dividing by
$\epsilon_j^2$ and taking the common probability limit on
the right contributes another factor of two:
\begin{equation}
 s_*^2\abs{\int\varphi'\,\dd P}^2
 \le 8L\int\varphi^2\,\dd P
 \qquad(\varphi\in C_c^\infty(\mathbb R),\ \varphi\text{ real}).
 \label{eq:airy-eight}
\end{equation}
The use of tests on the whole line, including at zero, is
essential for the boundary condition.

\subsection{A measure lemma and the boundary trace}

\begin{lemma}[Square-root Sobolev regularity from a measure inequality]
\label{lem:airy-measure}
Suppose a Borel probability $P$ on $\mathbb R$ satisfies
$\abs{\int\varphi'\,\dd P}\le
 M(\int\varphi^2\,\dd P)^{1/2}$ for some finite $M\ge0$
and every real $\varphi\in C_c^\infty(\mathbb R)$.
Then $P=\psi^2\,\dd x$ for a nonnegative
$\psi\in H^1(\mathbb R)$ with $\norm\psi_2=1$ and
$\norm{\psi'}_2^2\le M^2/4$.
\end{lemma}
\begin{proof}
Convolve $P$ with a centered Gaussian density $G_\delta$ of
variance $\delta^2>0$, giving a strictly positive smooth density
$p_\delta$. The original inequality applies to
$F=\varphi*G_\delta$: although $F$ is not compactly supported,
multiply it by a smooth cutoff $\chi(x/n)$ equal to one near
zero and let $n\to\infty$. Both the functions and derivatives
are uniformly bounded and converge pointwise to $F,F'$;
dominated convergence under the probability $P$ gives the
extension. By symmetry of the Gaussian, $F'=\varphi'*G_\delta$,
and Jensen gives $F^2\le\varphi^2*G_\delta$. Fubini transfers
the original inequality to $p_\delta\,\dd x$ with the same
constant $M$. Integrating by parts against compact smooth
$\varphi$ yields
\[
 \abs{\int\varphi p_\delta'\,\dd x}
 \le M\left(\int\varphi^2 p_\delta\,\dd x\right)^{1/2}.
\]
Use the legal smooth compact test
$\varphi=\chi_n p_\delta'/p_\delta$, where
$0\le\chi_n\le1$ are smooth compact cutoffs tending pointwise
to one. Since $p_\delta>0$, each test is well defined.
Writing $I_n=\int\chi_n(p_\delta')^2/p_\delta$ gives
\[
 I_n\le M\left(\int\chi_n^2(p_\delta')^2/p_\delta\right)^{1/2}
 \le M\sqrt{I_n}.
\]
Hence $I_n\le M^2$ and Fatou yields
$\int(p_\delta')^2/p_\delta\le M^2$.
Thus $\psi_\delta=\sqrt{p_\delta}$ has unit $L^2$ norm and
belongs to $H^1(\mathbb R)$ with
$\norm{\psi_\delta'}_2^2\le M^2/4$, by the classical derivative
formula (also its distributional derivative).

Along a sequence $\delta\downarrow0$, weak $H^1$ compactness
and Rellich compactness on bounded intervals give, by diagonal
extraction, a nonnegative limit $\psi$ with local strong
$L^2$ convergence. Cauchy--Schwarz gives local $L^1$
convergence of the squares. Since $p_\delta\,\dd x\Rightarrow P$
by Gaussian approximate identity, compact smooth tests identify
$P=\psi^2\,\dd x$ as Borel measures. The total mass of $P$
is one, so there is no loss of norm in this identification.
Weak lower semicontinuity of the derivative norm gives
$\norm{\psi'}_2^2\le M^2/4$.
\end{proof}

Apply Lemma~\ref{lem:airy-measure} to \eqref{eq:airy-eight}
with $M^2=8L/s_*^2$. Then
\begin{equation}
 P=\psi^2\,\dd x,\qquad
 \norm{\psi'}_2^2\le\frac{2L}{s_*^2}.
 \label{eq:airy-bound}
\end{equation}
The limiting probability $P$ is supported on $[0,\infty)$,
so $\psi=0$ almost everywhere on the negative half-line.
Its full-line $H^1$ representative is continuous at zero,
forcing the Dirichlet trace $\psi(0)=0$. Also
$\int x\psi^2\,\dd x\le1$ on the half-line by the weak
mean-cap argument for $P_j$. Neither the support nor the
mean bound relies on the intermediate Gaussian-smoothed
measures respecting a physical cap; smoothing here is
solely an analytic regularization of the limiting measure.
This derives the trace and regularity even if every
approximating reference law is singular.

\subsection{Closure of the sharp constant and asymptotic shape}

By Lemma~\ref{lem:airy-kinetic} and \eqref{eq:airy-bound},
$L\ge s_*^2T_*/2$. From \eqref{eq:airy-decompose},
on the subsequence realizing a finite liminf of scaled
deficits,
\[
 \liminf_j\lambda_j^2\Delta_j
 \ge\sqrt K\,L\ge B_*.
\]
This covers every sequence of feasible pairs, since an
infinite liminf already satisfies the bound. In particular
it applies to the actual maximizing pairs in
Theorem~\ref{thm:finite-critical-variational} (or to pairs
within $o(\lambda_j^{-2})$ of the maximum).
The feasible Airy witness \eqref{eq:airy-translation} supplies
the reverse limsup, proving \eqref{eq:airy-main}.
Factoring $K-C_{\rm ind}^2$ and using
$C_{\rm ind}(\lambda)\to\sqrt K$ proves
\eqref{eq:airy-equivalent}.

\begin{corollary}[Necessary asymptotic saturation conditions]
\label{cor:airy-shape}
For any sequence of feasible pairs with
$\lambda_j\to\infty$ and
$\lambda_j^2\Delta_j\to B_*$, one has
\[
 \lambda_j^2(K-m_j)\to0,\qquad
 (x\mapsto x/\lambda_j)_\# Q_j
 \Rightarrow\psi_*^2\,\dd x .
\]
The unused signal-energy mass and truncated squared signal
spread in \eqref{eq:airy-mass}--\eqref{eq:airy-gap} are
$o(\lambda_j^{-2})$.
\end{corollary}
\begin{proof}
The normalized-affinity part of \eqref{eq:airy-decompose}
has scaled liminf at least $B_*$: the preceding shift and
measure argument applies on every subsequence of bounded
scaled deficit and gives $L\ge s_*^2T_*/2$.
If the mass term has positive scaled lower bound on a
subsequence, the sum exceeds $B_*$ there. Thus
$\lambda_j^2(\sqrt K-\sqrt{m_j})\to0$, equivalently
$\lambda_j^2(K-m_j)\to0$ since $m_j\to K$.
The energy and spread statements follow from the gap.
Now $(1-A_j)/\epsilon_j^2\to s_*^2T_*/2$. Every weak
subsequential limit of the scaled references has the
properties in \eqref{eq:airy-bound}, hence kinetic
energy at most $T_*$ and at least $T_*$ by the mean cap
and Dirichlet minimum. It must have mean one and the unique
nonnegative minimizing amplitude \eqref{eq:airy-profile}.
Tightness gives weak convergence of the entire sequence.
\end{proof}

The corollary is not a total-variation convergence statement:
discrete reference laws can remain singular relative to a
continuous limit. It also does not imply finite-$\lambda$
uniqueness. In particular no estimate of the affinity of a
mixture by an upper average of individual-shift affinities is
used; concavity would give the reverse inequality. Rather, the
nonnegative mass cost and phase-weighted tail bound recover
a single limiting drift and the sharp kinetic constraint for
every changing mixture.

\subsection{Constant, precedents, and scope}

Numerically $s_*\simeq2.3311223704$, $K\simeq1.4492227076$,
$a_{\rm A}\simeq2.3381074105$, $T_*\simeq1.8936059183$ and
$B_*\simeq6.1938019701$. The fractional-deficit prefactor
$B_*/\sqrt K\simeq5.1450517900$, while the squared-coefficient
prefactor $2\sqrt K B_*\simeq14.9126517713$.
For illustration, evaluation of the feasible witness
\eqref{eq:airy-translation} gives the following rounded
values; these are not finite-cap optima or rigorous numerical
enclosures:
\begin{center}
\begin{tabular}{@{}rr@{}}
\toprule
$\lambda$ & $\lambda^2\Delta_*(\lambda)$\\
\midrule
10 & 5.63177229\\
30 & 6.02330310\\
100 & 6.14473245\\
300 & 6.17765351\\
1000 & 6.18897959\\
\bottomrule
\end{tabular}
\end{center}
The two accompanying numerical checks use respectively the
squared difference of translated Airy amplitudes and
high-precision direct overlap; the analytic proof does not
depend on these finite quadratures.

Mean-energy constrained minimum-phase-variance states with
Airy number amplitudes were identified by Summy and Pegg
\cite{summy1990}. Berry \emph{et al.}~\cite{berry2012}
give the canonical phase asymptotic constant
$k_C=2(a_{\rm A}/3)^{3/2}$ in their discussion after
Eq.~(21) and the adjacent-number overlap expansion in
Sec.~V A, Eqs.~(75)--(78). Thus $k_C^2=T_*$:
$k_C$ is the asymptotic Holevo standard-deviation constant,
not the variance constant or the binary-discrimination
constant $B_*$. Adjacent-number overlap is the lattice
counterpart of the translated square-root overlap in
\eqref{eq:airy-translation}.
We do not claim novelty for the Airy profile, the
mean-energy kinetic minimum, or the canonical phase-error
power law. Those fixed-shift overlap results do not by
themselves control a phase-weighted convolution with an
optimizing mixture of shifts. The model-specific extension
here is \eqref{eq:airy-decompose}--\eqref{eq:airy-tail},
the weak shift limit \eqref{eq:airy-shift}, the exact
factor eight in \eqref{eq:airy-eight}, and the full-line
measure argument giving the Dirichlet constraint; together
these multiply the known kinetic constant by the actual
prefactor $\sqrt K s_*^2/2$ for the full independent
binary-discrimination variational coefficient. The literature
comparison is targeted, not an exhaustive priority claim.

The result refines the independent-versus-arbitrary-joint
comparison for $\lambda\ge s_*$ only in the stated
sequential limit. It neither replaces the finite-angle
state-uniform bound of Theorem~\ref{thm:ind} nor strengthens
its hypotheses. No uniform simultaneous finite-angle
expansion, finite-critical exact maximizing law, passive
critical optimality, or coefficient for separably correlated
or other intermediate preparation classes is inferred.
No further phase calibration or reference return is allowed
or assumed.

%% file: coherent-reference.tex
\section{The photon-mean boundary for a coherent reference}
\label{sec:coherent-reference}

The preceding sections optimize over all independently prepared reference
number laws with a given mean cap. A coherent state has a much narrower
number distribution than the engineered references used in those
constructions. We therefore keep the same binary experiment, signal mean
cap, independence and invariant readout, but restrict the reference to
one physical coherent state $\ket{\alpha}$ of prescribed mean
$R=\abs{\alpha}^2$. This is a restriction on preparation, not on the
terminal measurement; it is not the arbitrary-law cap optimization in
Theorems~\ref{thm:all}--\ref{thm:ind}. The relative preparation convention
of Sec.~\ref{sec:scope} is retained.

For fixed $E>0$, define
\begin{equation}
 d_{\rm coh}(E,R,\theta)=
 \sup_{\Tr(n_A\rho_A)\le E}
 D_\theta\bigl(\rho_A\otimes\ket{\alpha}\!\langle\alpha\rvert\bigr),
 \qquad \sigma=\sqrt R,\qquad \lambda_h=h\sigma .
 \label{eq:coh-model}
\end{equation}
Here $D_\theta$ is exactly \eqref{eq:distance}, with all bounded
total-number-conserving effects admitted; no auxiliary physical mode,
preparation label, postselection or calibration datum is supplied. The
phase of $\alpha$ does not affect this optimum under the granted relative
preparation convention. The means are dimensionless photon numbers.
The signed phase alternative is known and $h=\abs\theta>0$ is its
dimensionless magnitude. Equal-prior success is $(1+d_{\rm coh})/2$.
We take the joint limit $h\to0$, $R\to\infty$ along arbitrary paths,
including nonintegral $R$. The coherent scaled resource $\lambda_h$
differs from the engineered-reference scaled cap $hR$.

Write $\phi(z)=(2\pi)^{-1/2}e^{-z^2/2}$ and retain $f$, $K$, $s_*$
from \eqref{eq:constants}--\eqref{eq:functions}.

\begin{theorem}[Sharp coherent-reference crossover]
\label{thm:coh-crossover}
Fix $E>0$ and take the stated joint limit.
\begin{enumerate}
\item If $\lambda_h\to0$, then
\begin{equation}
 \frac{d_{\rm coh}(E,R,\theta)}{h\sqrt{E\sigma}}
 \longrightarrow C_0=2^{1/4}e^{-1/4}.
 \label{eq:coh-sub}
\end{equation}
This is an $h\sqrt E\,R^{1/4}$ law, with no lower bound on the
angle relative to $R$.

\item If $\lambda_h\to\lambda\in(0,\infty)$, then
\begin{equation}
 \frac{d_{\rm coh}(E,R,\theta)}{\sqrt{Eh}}
 \longrightarrow C_{\rm coh}(\lambda),
 \label{eq:coh-critical}
\end{equation}
where
\begin{align}
 C_{\rm coh}(\lambda)
 &=\max_{\substack{\mu\ge0\text{ on }(0,\infty)\\
                         \mu((0,\infty))\le1}}
 \int_{\mathbb R}
 \sqrt{\phi(z)\int_{(0,\infty)} f(\lambda u)\phi(z-u)\,\dd\mu(u)}
 \,\dd z
 \label{eq:coh-variational}\\
 &=\max_{a>0}\sqrt{f(\lambda a)}\,e^{-a^2/8}
 =\sqrt{f(\lambda a_\lambda)}\,e^{-a_\lambda^2/8}.
 \label{eq:coh-atom}
\end{align}
The unique maximizing energy measure in \eqref{eq:coh-variational}
is $\delta_{a_\lambda}$, where $a_\lambda$ is the unique solution in
$(0,s_*/\lambda)$ of
\begin{equation}
 \lambda\cot(\lambda a_\lambda/2)-\frac1{a_\lambda}
 =\frac{a_\lambda}{2}.
 \label{eq:coh-stationary}
\end{equation}
For every finite positive $\lambda$,
$0<C_{\rm coh}(\lambda)<\sqrt K$.
\item On general paths,
\begin{equation}
 \frac{d_{\rm coh}(E,R,\theta)}{\sqrt{Eh}}\longrightarrow\sqrt K
 \quad\Longleftrightarrow\quad h\sqrt R\longrightarrow\infty .
 \label{eq:coh-full}
\end{equation}
An eventually positive lower fraction of $\sqrt{Eh}$ is attained if
and only if $\liminf h\sqrt R>0$.
\end{enumerate}
\end{theorem}

In particular, a coherent mean of order $h^{-2}$ gives a nontrivial
critical coefficient, and full recovery requires $h^2 R\to\infty$.
Under optimized arbitrary independent reference preparation the
corresponding order threshold is $\liminf hR>0$ and full recovery
requires $hR\to\infty$. For example, $R=h^{-3/2}$ suffices for the
engineered-reference full coefficient but is subcritical for a coherent
state. The distinction is not a statement about optimal reference
variance under a mean constraint; it follows below from the exact
Poisson sector law.

\subsection{Exact sector distance and a uniform near-vacuum estimate}

The coherent number law is
\begin{equation}
 q_j=e^{-R}\frac{R^j}{j!}\quad(j\ge0),\qquad q_j=0\quad(j<0).
 \label{eq:coh-poisson}
\end{equation}
For a pure signal, let $p_n$ be its number law. In the notation of
\eqref{eq:weights}, put $w_{tn}=p_nq_{t-n}$,
$S_t=\sum_nw_{tn}$, $O_t=\sum_nw_{tn}e^{-in\theta}$,
$Z_t=S_t-O_t$, and $F_t=\sum_nw_{tn}v(n)$ with
$v(n)=4\sin^2(hn/2)$. The sums are over $0\le n\le t$.
The two unnormalized sector vectors have equal squared norm $S_t$,
and their overlap is $O_t$. Their rank-at-most-two outer-product
difference has trace zero and squared Hilbert--Schmidt norm
$2(S_t^2-\abs{O_t}^2)$. Consequently the exact half-distance has the
forms
\begin{align}
 D&=\sum_t D_t,\qquad
 D_t=\sqrt{S_t^2-\abs{O_t}^2}
 =2\sqrt{\sum_{i<j}w_{ti}w_{tj}\sin^2(\theta(j-i)/2)},
 \label{eq:coh-pair}\\
 D_t^2&=S_tF_t-\abs{Z_t}^2 .
 \label{eq:coh-sf}
\end{align}
The final identity uses $2\operatorname{Re}Z_t=F_t$.
These formulas include zero or collinear sectors and no phase
convention of the pure coefficients appears in the overlap.

For completeness the mixed-signal domination of Sec.~\ref{sec:sector}
applies without changing the fixed coherent reference. Purify the signal
mathematically as $\sum_n\ket n\ket{\xi_n}$ with
$\norm{\xi_n}^2=p_n=\langle n|\rho_A|n\rangle$, and lift the optical
phase and projections by identity on the auxiliary space.
Distinct optical number labels are orthogonal, so the projected
lifted vector overlaps and norms are exactly those above even if
the auxiliary vectors are not orthogonal. Partial trace commutes with
the phase and pinching, by trace-norm convergence of their block sums,
and contracts the Hermitian trace norm. The lifted value is reproduced
by the actual two-mode pure product with signal coefficients
$\sqrt{p_n}$ and reference $\ket\alpha$. Monotone convergence of
bounded number truncations gives the same signal mean. Thus the
supremum in \eqref{eq:coh-model} equals the supremum of
\eqref{eq:coh-pair} over all $p$ of mass one and mean at most $E$.
This does not assume individually energy-capped mixed components or
grant a physical purification. Since the trace-zero pinched difference
is block diagonal, its positive spectral projection (the direct sum
of sector positive projections) attains the half-norm with a bounded
number-conserving effect, as in Sec.~\ref{sec:sector}.
In particular $D_t\le S_t$ and $\sum_t S_t=1$.

Use the unsquared affinity $\mathcal A(X,Y)=\sum_t\sqrt{X_tY_t}$
or the corresponding integral for nonnegative finite densities.
Write $\norm{\cdot}_1$ for the full $\ell^1$ or $L^1$ difference
of laws or densities (not its half). For two pairs of finite
nonnegative densities,
\begin{equation}
 \abs{\mathcal A(X,Y)-\mathcal A(X',Y')}
 \le\sqrt{\norm{X-X'}_1\,\operatorname{mass}(Y)}
 +\sqrt{\operatorname{mass}(X')\,\norm{Y-Y'}_1}.
 \label{eq:coh-aff-cont}
\end{equation}
The proof is subtraction and Cauchy--Schwarz with
$\abs{\sqrt x-\sqrt y}^2\le\abs{x-y}$. All discrete statements extend
to infinite tails by summability. By \eqref{eq:coh-sf} and
$\sqrt X-\sqrt{X-Y}\le\sqrt Y$ for $0\le Y\le X$,
\begin{align}
 0\le\mathcal A(S,F)-D
 &\le\sum_t\abs{Z_t}
 \le\sum_{t,n}w_{tn}\abs{1-e^{-in\theta}}\le Eh,
 \label{eq:coh-z}\\
 \sum_tF_t&=\sum_n p_n h n f(hn)\le KEh .
 \label{eq:coh-fmass}
\end{align}
In particular $D\le\sqrt{KEh}$, also the unrestricted benchmark
to leading order by Sec.~\ref{sec:upper}.

The exact Poisson ratio $q_{j+1}/q_j=R/(j+1)$ proves unimodality.
Hence $\norm{q_{\cdot-1}-q}_1=2\max_jq_j$ by telescoping the
rise and fall, including an integral-$R$ plateau. Integer shifts
and the triangle inequality yield
\begin{equation}
 \norm{q_{\cdot-n}-q}_1\le2n\max_jq_j,\qquad
 \norm{S-q}_1\le2E\max_jq_j=O(E/\sigma).
 \label{eq:coh-shift}
\end{equation}
The last estimate is Stirling at the mode $\lfloor R\rfloor$.
Applying \eqref{eq:coh-aff-cont} to \eqref{eq:coh-z} gives
\begin{equation}
 \left|\frac{D}{\sqrt{Eh}}-
          \mathcal A\left(q,\frac{F}{Eh}\right)\right|
 \le\sqrt{Eh}+\sqrt{2KE\max_jq_j}.
 \label{eq:coh-near}
\end{equation}
There is no finite-second-moment hypothesis. This approximation is
uniform at the $\sqrt{Eh}$ scale but is not used to infer a
subcritical relative error.

\subsection{Uniform shifted Poisson histogram limit}

For integer-indexed masses $r_t$ extended by zero, define the histogram
$H_R r$ to have value $\sigma r_t$ on
$I_t=[(t-R)/\sigma,(t+1-R)/\sigma)$. It preserves mass,
$L^1$ differences and unsquared affinity. With $Q_R=H_Rq$,
\begin{equation}
 H_R(q_{\cdot-n})(z)=Q_R(z-n/\sigma),\qquad
 \varepsilon_R:=\norm{Q_R-\phi}_1\longrightarrow0 .
 \label{eq:coh-hist}
\end{equation}
We show the second statement directly to control the translations
in the first. For any fixed $M$, and integer $j=R+\sigma x$ with
$\abs x\le M$, Stirling with remainder $O(1/j)$ gives
\[
 \log(\sigma q_j)=-\tfrac12\log(2\pi)-\tfrac{x^2}{2}
                    +O_M(\sigma^{-1}).
\]
Indeed the exponential part is
$-R[(1+x/\sigma)\log(1+x/\sigma)-x/\sigma]$;
the remaining prefactor contributes
$-\frac12\log(2\pi)-\frac12\log(1+x/\sigma)+O(1/j)$.
The cell width $1/\sigma$ gives compact-uniform density convergence.
Outside $\abs z\le M$ the histogram mass is bounded by
$\Pr(\abs{J-R}\ge M\sigma-1)\le (M-1/\sigma)^{-2}$ for
$J\sim\mathrm{Poisson}(R)$ and $M>1/\sigma$, using its exact
variance $R$. Gaussian tails also vanish. First let $R$ increase at
fixed $M$, then let $M$ increase. This proves $L^1$ convergence,
without rounding $R$ or ignoring the exact zero left tail.

The essential translation estimate is
\begin{equation}
 \norm{H_R(q_{\cdot-n})-\phi(\cdot-n/\sigma)}_1=\varepsilon_R
 \quad\text{for every integer }n\ge0.
 \label{eq:coh-trans-uniform}
\end{equation}
There is no upper bound on $n/\sigma$ here. For a single integer
shift $N$ with $N/\sigma\to a\in[0,\infty)$,
\begin{equation}
 H_R^{\rm aff}(N):=\sum_t\sqrt{q_tq_{t-N}}
 \longrightarrow \int\sqrt{\phi(z)\phi(z-a)}\,\dd z=e^{-a^2/8}.
 \label{eq:coh-aff-shift}
\end{equation}
Use \eqref{eq:coh-aff-cont}, translation continuity of the
Gaussian in $L^1$, and completion of the square.
A direct estimate, useful for $N/\sigma\to0$, is
\begin{equation}
 1-H_R^{\rm aff}(N)
 \le\tfrac12\norm{q-q_{\cdot-N}}_1\le N\max_jq_j ,
 \label{eq:coh-smallshift}
\end{equation}
since $\sqrt{ab}\ge\min(a,b)$ for nonnegative $a,b$.

\subsection{Critical reduction for arbitrary changing energy laws}

For each legal input define a positive energy subprobability on
$(0,\infty)$ by
\begin{equation}
 \mu_h=\sum_{n\ge1}\frac{np_n}{E}\,\delta_{n/\sigma}.
 \label{eq:coh-energy}
\end{equation}
Its mass is at most one and no moment constraint on $\mu_h$ is
asserted. In particular it need not be tight along a family of
inputs. Exactly,
\[
 H_R\left(\frac{F}{Eh}\right)(z)
 =\int f(\lambda_h u)Q_R(z-u)\,\dd\mu_h(u).
\]
For $\lambda_h\to\lambda\in(0,\infty)$,
$\sup_{u\ge0}\abs{f(\lambda_h u)-f(\lambda u)}\to0$:
on bounded intervals use uniform continuity, while on the
complement use $f(\beta u)\le4/(\beta u)$ and a positive lower
bound on $\beta=\lambda_h,\lambda$. By
\eqref{eq:coh-trans-uniform},
\begin{multline}
 \left\|H_R\left(\frac{F}{Eh}\right)
       -\int f(\lambda u)\phi(\cdot-u)\,\dd\mu_h(u)\right\|_1\\
 \le K\varepsilon_R+
 \sup_{u\ge0}\abs{f(\lambda_h u)-f(\lambda u)}
 \longrightarrow0 .
 \label{eq:coh-mix}
\end{multline}
All error bounds are uniform over the legal signal class.
Applying \eqref{eq:coh-aff-cont} and \eqref{eq:coh-near}
shows that $D/\sqrt{Eh}$ differs by $o(1)$, uniformly, from the
functional in \eqref{eq:coh-variational} evaluated at the
actual changing $\mu_h$. This yields the variational supremum as
an upper bound without interchanging a weak limit of the input
laws and the optimization.

\begin{lemma}[Gaussian supporting hyperplane]
\label{lem:coh-tangent}
For a nonnegative measurable weight $w$ on $(0,\infty)$ define
\[
 J_w(\mu)=\int\sqrt{\phi(z)m_\mu(z)}\,\dd z,
 \qquad m_\mu(z)=\int w(u)\phi(z-u)\,\dd\mu(u).
\]
Let $a>0$ with $0<w(a)<\infty$. If
\begin{equation}
 w(u)e^{-au/2}\le w(a)e^{-a^2/2}\quad(u>0),
 \label{eq:coh-tilt}
\end{equation}
then $\delta_a$ maximizes $J_w$ over subprobabilities, with
value $\sqrt{w(a)}e^{-a^2/8}$. If the inequality is strict
away from $a$, the maximizing measure is unique.
\end{lemma}
\begin{proof}
Put $m_a=w(a)\phi(\cdot-a)>0$. Pointwise concavity gives
$\sqrt x\le\sqrt y+(x-y)/(2\sqrt y)$ for $y>0$.
After multiplication by $\sqrt\phi$ and integration,
\[
 J_w(\mu)\le\tfrac12 J_w(\delta_a)
    +\tfrac12\int\frac{\sqrt{\phi(z)}}{\sqrt{m_a(z)}}m_\mu(z)\,\dd z .
\]
The integrated linear kernel is
\begin{equation}
 \int\frac{\sqrt{\phi(z)}}{\sqrt{m_a(z)}}
       w(u)\phi(z-u)\,\dd z
 =\frac{w(u)}{\sqrt{w(a)}}e^{-au/2+3a^2/8}.
 \label{eq:coh-tangent-kernel}
\end{equation}
Indeed $\sqrt{\phi(z)/\phi(z-a)}=e^{-az/2+a^2/4}$;
the normal moment generating function supplies
$e^{-au/2+a^2/8}$. By \eqref{eq:coh-tilt} the kernel is
bounded above by $J_w(\delta_a)=\sqrt{w(a)}e^{-a^2/8}$.
Tonelli applies to the nonnegative linear integrand and the
mass bound on $\mu$ proves the upper bound, including for unbounded
$w$ satisfying the hypothesis. Equivalently one may bound
$J_w(\mu)^2$ by $J_w(\delta_a)$ times the same integrated
linear term by weighted Cauchy--Schwarz. Equality under strict
\eqref{eq:coh-tilt} requires mass one and support at $a$,
since any positive mass away from $a$ gives a strictly positive
integrated deficit. The atom attains equality.
\end{proof}

For $w(u)=f(\lambda u)$, the unique global maximum of $f$ is
$s_*$, as shown in Sec.~\ref{sec:upper}: on $(0,\pi)$
the stationary equation is $\tan(s/2)=s$, with
$\tan x/x$ strictly increasing on $(0,\pi/2)$, and for
$s\ge\pi$ the bound $f(s)\le4/\pi<f(2\pi/3)=9/(2\pi)$
excludes later lobes. On $(0,s_*/\lambda]$,
\[
 (\log w)'=\lambda\cot(\lambda u/2)-1/u,\qquad
 (\log w)''=-\tfrac{\lambda^2}{2}\csc^2(\lambda u/2)+1/u^2
 \le-1/u^2 .
\]
The inequality follows from $\sin x\le x$ on the positive first
lobe. Thus the derivative of $\log w-u^2/4$ decreases from
$+\infty$ to $-s_*/(2\lambda)$ and has a unique zero
$a=a_\lambda$ in the stated interval. This is exactly
\eqref{eq:coh-stationary}, which also gives
$(\log w)'(a)=a/2$. The logarithm $\log w-au/2$ is strictly
concave on that interval, so its unique maximum there is $a$.
For $u\ge s_*/\lambda$ the global bound $w(u)\le K$ and
monotonically decreasing $e^{-au/2}$ give
\[
 w(u)e^{-au/2}\le K e^{-a s_*/(2\lambda)}
                 <w(a)e^{-a^2/2}.
\]
Hence \eqref{eq:coh-tilt} is strict away from $a$ on the entire
half-line, including every later lobe and zero. Lemma~\ref{lem:coh-tangent}
then proves the maximum and uniqueness in
\eqref{eq:coh-variational}--\eqref{eq:coh-atom}.
Positivity and strict deficit follow because $a>0$ and
$0<w(a)\le K$.

We shall also use the lemma for the unbounded weight $w(u)=u$.
With $a=\sqrt2$, the function $u e^{-au/2}$ has its unique maximum
at $u=2/a=a$. Therefore
\begin{equation}
 J_{u}(\mu)\le \sqrt{\sqrt2}\,e^{-2/8}=C_0
 \quad\text{for every subprobability }\mu ,
 \label{eq:coh-linear}
\end{equation}
where the subscript $u$ denotes the weight function
$u\mapsto u$. No additional moment is necessary by the lemma.

\subsection{Subcritical converse uniform at arbitrarily small angles}

The absolute error in \eqref{eq:coh-near} is not sufficient after
division by $h\sqrt{E\sigma}$ when $h\sigma\to0$.
We instead start from the exact pair identity
\eqref{eq:coh-pair} and the global estimate
$2\abs{\sin(hg/2)}\le hg$ for a positive gap $g$.
Fix a real $L\ge2$ and partition all unordered pairs $i<j$
into the following three disjoint classes:
\begin{enumerate}
\item[(I)] $j\le L\sigma$;
\item[(II)] $j>L\sigma$, $j-i<L\sigma/2$;
\item[(III)] $j>L\sigma$, $j-i\ge L\sigma/2$.
\end{enumerate}
Let $D_{\rm I},D_{\rm II},D_{\rm III}$ be their respective
square-root contributions summed over sectors, with the factor
two of \eqref{eq:coh-pair}. By square-root subadditivity
$D\le D_{\rm I}+D_{\rm II}+D_{\rm III}$.

\paragraph{I. Bounded upper number.}
Use $(j-i)^2\le j^2$ to obtain
\[
 D_{\rm I}\le h\sum_t\sqrt{S_t
                         \sum_{1\le j\le L\sigma} j^2w_{tj}} .
\]
Define \[ V_t=(E\sigma)^{-1}\sum_{1\le j\le L\sigma}j^2p_jq_{t-j}. \]
Its mass is at most $L$, and its histogram is exactly
$\int_{(0,L]}u Q_R(\cdot-u)\,\dd\mu_h(u)$.
With \eqref{eq:coh-shift}, \eqref{eq:coh-aff-cont} and
\eqref{eq:coh-trans-uniform}, the first affinity argument
$S$ can be replaced by $q$ at cost
$\sqrt{2LE\max_j q_j}$; the two histograms can then be
replaced by the corresponding Gaussian functions at total
cost at most $2\sqrt{L\varepsilon_R}$. Equation
\eqref{eq:coh-linear} applied to the restricted energy measure
thus yields
\begin{equation}
 \frac{D_{\rm I}}{h\sqrt{E\sigma}}
 \le C_0+\sqrt{2LE\max_jq_j}+2\sqrt{L\varepsilon_R}.
 \label{eq:coh-tail-I}
\end{equation}
The only second-moment expression used is truncated, with
the mass controlled by $L$ times the first-moment budget.

\paragraph{II. Both numbers large, nearby gap.}
Here $i>L\sigma/2$. If $B_t=\sum_{n>L\sigma/2}w_{tn}$, then
the pair product sum in this class is at most $B_t^2$.
The global sine estimate and the mean bound give
\begin{equation}
 D_{\rm II}\le h(L\sigma/2)\sum_t B_t\le h E .
 \label{eq:coh-tail-II}
\end{equation}
This step directly controls pairs of very high signal branches
that have a small relative gap.

\paragraph{III. Large gaps.}
Split into dyadic bands $d_r\le j-i<2d_r$ with
$d_r=2^r L\sigma/2$, $r\ge0$. For any band threshold $d>0$,
$j\ge d$. At least one of $\abs{t-i-R}$ and $\abs{t-j-R}$
is $\ge d/2$, because the reference number labels differ
by $j-i\ge d$. Extend $q$ by zero at negative labels
as above. For this band define
\begin{align*}
 A_t&=S_t,& A_t^{\rm b}&=\sum_i w_{ti}
                \mathbf 1_{\{\abs{t-i-R}\ge d/2\}},\\
 B_t&=\sum_{j\ge d}w_{tj},&
 B_t^{\rm b}&=\sum_{j\ge d}w_{tj}
                \mathbf 1_{\{\abs{t-j-R}\ge d/2\}} .
\end{align*}
The corresponding pair product sum in any sector is bounded
by $A_t^{\rm b}B_t+A_tB_t^{\rm b}$, even if pairs satisfying
both bad-reference conditions are counted twice.
Let $P_{\rm b}=\Pr(\abs{J-R}\ge d/2)$ for
$J\sim\mathrm{Poisson}(R)$ and $P_{\rm H}=\sum_{j\ge d}p_j$.
The four total masses are exactly
\[
 \sum_t A_t=1,\quad \sum_t A_t^{\rm b}=P_{\rm b},\quad
 \sum_t B_t=P_{\rm H},\quad
 \sum_t B_t^{\rm b}=P_{\rm H}P_{\rm b}.
\]
The factored last mass follows by summing over $t-j$ and $j$
using the initial product law. It would not hold for
arbitrary correlated inputs. Square-root subadditivity,
Cauchy--Schwarz over sectors and the gap bound $2d$ give
\begin{align*}
 D_{\rm band}
 &\le2hd\sum_t\bigl(\sqrt{A_t^{\rm b}B_t}
                           +\sqrt{A_t B_t^{\rm b}}\bigr)\\
 &\le4hd\sqrt{P_{\rm H}P_{\rm b}}
 \le4h\sqrt{Ed}\sqrt{P_{\rm b}}
 \le 8h\sqrt E\,\sigma/\sqrt d .
\end{align*}
Here the two estimates are the exact mean bound
$P_{\rm H}\le E/d$ and Chebyshev
$P_{\rm b}\le4R/d^2=4\sigma^2/d^2$, not a fitted Gaussian
tail. Summing the bands gives
\begin{equation}
 \frac{D_{\rm III}}{h\sqrt{E\sigma}}
 \le\frac{8\sqrt{2/L}}{1-2^{-1/2}} .
 \label{eq:coh-tail-III}
\end{equation}
All terms are nonnegative, so the possibly infinite sums
are justified by monotone convergence; the dyadic majorant
is summable. This includes arbitrarily large $j-i$ for which
$h(j-i)$ need not be small.

Combining \eqref{eq:coh-tail-I}--\eqref{eq:coh-tail-III},
uniformly over all legal signal states and positive $h$,
\begin{multline}
 \frac{D}{h\sqrt{E\sigma}}
 \le C_0+\sqrt{2LE\max_jq_j}+2\sqrt{L\varepsilon_R}
     +\sqrt{E/\sigma}\\
     +\frac{8\sqrt{2/L}}{1-2^{-1/2}} .
 \label{eq:coh-sub-uniform}
\end{multline}
Taking $R\to\infty$ at fixed $L$ and then $L\to\infty$
proves the subcritical upper coefficient. The bound never
divides an absolute critical error by a vanishing
$\sqrt{\lambda_h}$, and no rate relation between $h$ and
$R$ has been introduced.

\subsection{An unconditional optical witness and the pathwise limits}

For integer $N>E$, take the actual pure product
\[
 \left(\sqrt{1-b}\ket0+\sqrt b\ket N\right)_A\otimes
 \ket\alpha_B,\qquad b=E/N .
\]
It saturates the signal mean and has precisely the prescribed
coherent reference mean. Only the pair $0,N$ contributes.
Equation \eqref{eq:coh-pair} gives
\begin{equation}
 D_N=2\sqrt{b(1-b)}\abs{\sin(hN/2)}H_R^{\rm aff}(N).
 \label{eq:coh-witness}
\end{equation}
For each sector, the positive projection of the difference of the
two unnormalized optical vectors implements the half-norm in
\eqref{eq:coh-witness}. Its direct sum commutes with total number
and is one of the allowed two-outcome measurements. There is
no favorable-sector normalization or physical ancilla. In
particular this is not a claim of an implementation by passive
linear optics followed by photon-number resolution or by homodyne
detection. In the two normalizations the exact formula reads
\begin{align}
 \frac{D_N}{\sqrt{Eh}}
 &=\sqrt{(1-E/N)f(hN)}\,H_R^{\rm aff}(N),
 \label{eq:coh-witness-critical}\\
 \frac{D_N}{h\sqrt{E\sigma}}
 &=\sqrt{(1-E/N)N/\sigma}\,
       \abs{\sinc(hN/2)}H_R^{\rm aff}(N),
 \label{eq:coh-witness-sub}
\end{align}
where $\sinc x=\sin x/x$ extended continuously at zero.
The vacuum-depletion factor $\sqrt{1-E/N}$ cannot be
discarded at finite $N$.

On a subcritical path take $N$ nearest to $\sqrt2\sigma$.
Then $N/\sigma\to\sqrt2$, $hN\to0$ and $N\to\infty$.
Equations \eqref{eq:coh-aff-shift}, \eqref{eq:coh-witness-sub}
give $C_0$ and match \eqref{eq:coh-sub-uniform}, proving
\eqref{eq:coh-sub}. On a finite-critical path let $N$ be
nearest to $a_\lambda\sigma$. Then $N/\sigma\to a_\lambda$,
$hN\to\lambda a_\lambda$, and
\eqref{eq:coh-witness-critical} gives
$\sqrt{f(\lambda a_\lambda)}e^{-a_\lambda^2/8}$, matching
the uniform converse from \eqref{eq:coh-mix} and
Lemma~\ref{lem:coh-tangent}. This completes
\eqref{eq:coh-critical}.

If $h\sigma\to\infty$, choose $N$ nearest to $s_*/h$.
Then $hN\to s_*$, $N\to\infty$, $N/\sigma\to0$,
and \eqref{eq:coh-smallshift} gives $H_R^{\rm aff}(N)\to1$.
The witness asymptotically attains the universal upper
bound $\sqrt{KEh}$. Rounding changes the integer by at most
one half, harmless in each scale; $N>E$ eventually on all
three paths because $E$ is fixed.

Conversely, if $h\sigma$ fails to diverge, select a bounded
subsequence and then one with limit $\lambda\in[0,\infty)$.
At zero the subcritical law gives
$d_{\rm coh}/\sqrt{Eh}=(C_0+o(1))\sqrt{h\sigma}\to0$.
At finite positive $\lambda$ the strict critical deficit
excludes the unrestricted coefficient. This proves the
necessity in \eqref{eq:coh-full}. For the order criterion,
if $\liminf h\sigma=0$ a subsequence has vanishing normalized
distance. If $\liminf h\sigma>0$ but there were no eventual
positive lower fraction, a zero-ratio subsequence would
have a further subsequence with a finite positive or infinite
scaled-resource limit, both impossible by the limits just
proved. Thus the conclusions hold on arbitrary joint paths,
not only paths on which $h\sigma$ has a limit.

As sequential checks on the critical formula,
$\lambda\cot(\lambda a/2)\le2/a$ in the first lobe shows
$a_\lambda\le\sqrt2$; $f(\lambda u)\le\lambda u$ and
evaluation at $u=\sqrt2$ yield
$C_{\rm coh}(\lambda)/\sqrt\lambda\to C_0$ as
$\lambda\downarrow0$. At large $\lambda$,
$\sqrt K e^{-s_*^2/(8\lambda^2)}\le C_{\rm coh}(\lambda)
\le\sqrt K$ follows by evaluation at $s_*/\lambda$.
These sequential checks do not establish the simultaneous
endpoint laws by themselves.

The optimizer in \eqref{eq:coh-variational} is a unique
\emph{limiting energy measure}, not an identified finite-angle
optimizer among physical signal states. The proven witness
requires a diverging number gap and rare signal occupancy.
No general passive receiver equivalence, apparatus model,
additional reference, unknown relative-phase calibration,
loss law or uniform simultaneous finite-angle expansion is
implied. The result distinguishes an imposed Poisson number
law from optimization over independent mean-limited
reference laws within the same invariant measurement class.

The receiver restriction is treated separately in Sec.~\ref{sec:passcoh}: in the coherent subcritical regime the same leading coefficient is attained passively, but by a different signal, and the literal vacuum--Fock family cannot attain it with passive counting.

%% file: passive-coherent-reference.tex
\section{Sharp subcritical passive readout with a coherent reference}
\label{sec:passcoh}

Theorem~\ref{thm:coh-crossover} concerns all invariant effects for a
coherent reference. Its vacuum--Fock witness
\eqref{eq:coh-witness} uses the direct sum of sector-optimal effects.
We now restrict the receiver to a single passive two-mode
interferometer and ideal photon-number resolution (PNR) at both
outputs. The sharp subcritical coefficient survives this restriction,
but the literal vacuum--Fock witness does not. A different signal,
a rare coherent packet in superposition with vacuum, is needed for
the construction below.

\subsection{Receiver and sharp limiting statement}

Retain the preparation and relative-phase convention of
Sec.~\ref{sec:coherent-reference}. Write $\sigma=\sqrt R$,
$\beta=\sqrt R$ (real in this convention), and $h=\abs\theta$.
For a passive $U(2)$ transformation $V$ on the two optical modes,
write $P_\theta^{V,\rho_A}(k,l)$ for the probabilities of the two
output photon counts for input
$U_\theta(\rho_A\otimes\ket\beta\!\langle\beta\rvert)U_\theta^\dagger$
followed by $V$. The null has $\theta=0$. Define
\begin{equation}
 d_{\rm coh}^{\LO}(E,R,\theta)=
 \sup_{\substack{\rho_A:\,\Tr(n_A\rho_A)\le E\\
                    V\ {\rm passive}\ U(2)}}
 \frac12\sum_{k,l\ge0}\abs{P_\theta^{V,\rho_A}(k,l)
                          -P_0^{V,\rho_A}(k,l)} .
 \label{eq:passcoh-model}
\end{equation}
The reference is a single coherent state of \emph{exact} mean $R$.
The receiver setting can depend on the known binary pair and the
resources but is fixed before a trial; both counts are retained.
There is no ancillary optical mode, calibration readout, adaptive
setting, or postselection. The distance in \eqref{eq:passcoh-model}
is the full-record classical total variation (half the $\ell^1$
distance), not the distance of an assumed sector-optimal measurement.

Let $d_{\rm coh}^{\LO,{\rm Fock}}$ denote the same supremum restricted
to signals with support in $\operatorname{span}\{\ket0,\ket N\}$
for some integer $N\ge1$, allowing arbitrary density matrices on
that support subject to the mean cap, and optimizing also over $N$.

\begin{theorem}[Sharp coherent-reference subcritical passive coefficient]
\label{thm:passcoh}
Fix $E>0$. Along every joint path $R\to\infty$ and
$0<h=\abs\theta$ with $h\sqrt R\to0$,
\begin{align}
 \frac{d_{\rm coh}^{\LO}(E,R,\theta)}{h\sqrt{E\sigma}}
 &\longrightarrow C_0=2^{1/4}e^{-1/4},
 \label{eq:passcoh-limit}\\
 \frac{d_{\rm coh}^{\LO,{\rm Fock}}(E,R,\theta)}{h\sqrt{E\sigma}}
 &\longrightarrow 0 .
 \label{eq:passcoh-fock-limit}
\end{align}
The first limit holds also with an exact signal mean $E$.
It is attained to leading order by an actual signal superposition
of vacuum and a coherent state of diverging mean, a single real
beam splitter, and the full two-output count record; parity of just
one of these counts already attains the coefficient. The second
limit is uniform over the integer gap and all passive settings.
There is no lower bound on $h$ relative to $R$.
\end{theorem}

\subsection{Inherited all-state converse}

A passive transformation commutes with total photon number.
Conjugating the output PNR projectors to the input therefore gives
invariant effects; the sum over any subset of outcomes is also an
invariant effect. Since the total variation of two count laws equals
the supremum of their probability differences over subsets of
outcomes,
\begin{equation}
 d_{\rm coh}^{\LO}(E,R,\theta)
 \le d_{\rm coh}(E,R,\theta).
 \label{eq:passcoh-inclusion}
\end{equation}
In particular the supremum here is bounded by the actual uniform
inequality \eqref{eq:coh-sub-uniform}. With $q_j$ the Poisson law
\eqref{eq:coh-poisson}, extended by zero to negative indices, and
$\varepsilon_R=\norm{Q_R-\phi}_1$ as in \eqref{eq:coh-hist}, for
every fixed $L\ge2$ this implies
\begin{multline}
 \frac{d_{\rm coh}^{\LO}(E,R,\theta)}{h\sqrt{E\sigma}}
 \le C_0+\sqrt{2LE\max_jq_j}+2\sqrt{L\varepsilon_R}
       +\sqrt{E/\sigma}\\
       +\frac{8\sqrt{2/L}}{1-2^{-1/2}} .
 \label{eq:passcoh-upper}
\end{multline}
\begin{sloppypar}
The preceding proof of \eqref{eq:coh-sub-uniform} uses the exact
sector pair identity \eqref{eq:coh-pair}, the global sine bound
$2\abs{\sin(hg/2)}\le hg$ for gaps $g\ge0$, a truncated energy
measure, and a summable dyadic bound on all large gaps. In particular
its statement is uniform over $h>0$ and all legal signal states,
including mixed states and number laws with no finite second
moment. We do not replace it by the critical-scale approximation
\eqref{eq:coh-near}. First $R\to\infty$ at fixed $L$ eliminates
the three vanishing errors, since $\max_jq_j=O(\sigma^{-1})$ and
$\varepsilon_R\to0$. Then $L\to\infty$ gives the upper limit
$C_0$. This is inclusion of measurement classes, not a passive
implementation of the sector Helstrom effects.
\end{sloppypar}

\subsection{A rare coherent packet and one tuned beam splitter}

It suffices to treat $\theta=h>0$: complex conjugation in the number
basis preserves the reference with real amplitude and reverses the
known angle, and the conjugated signal and conjugated passive
transformation are admissible. Use a fixed $a>0$ and set
\begin{equation}
 \nu=a\sigma,\qquad \alpha=\sqrt{\nu},\qquad b=E/\nu,\qquad
 \ket{\psi}=\sqrt{1-b}\ket0+i\sqrt b\ket\alpha .
 \label{eq:passcoh-signal}
\end{equation}
Here $\nu$ is a coherent-state mean, not an integer number
eigenvalue, and $\nu>E$ eventually. The coefficients' relative
factor $i$ makes the normalization exact:
$\langle0|\alpha\rangle=e^{-\nu/2}$ is real, so its cross term
has zero real part. Equivalently the actual signal probabilities
are $p_0=1-b+b e^{-\nu}$ and
$p_n=b e^{-\nu}\nu^n/n!$ for $n\ge1$, not a distribution with
vacuum probability $1-b$ exactly. They sum to one and
$\langle\psi|n_A|\psi\rangle=b\nu=E$ exactly. The reference remains
independently prepared as $\ket\beta$, of exact mean $R$.
The input is a pure product, not a rare classical mixture or
a conditional preparation.

Take the real mode transformation
$(x,y)\mapsto (cx-sy,sx+cy)$ with
\begin{equation}
 \tan\vartheta=\frac{\alpha}{2\beta},\quad
 c=\cos\vartheta,\quad s=\sin\vartheta,\quad
 s^2=\frac{\nu}{4R+\nu},\quad c^2=\frac{4R}{4R+\nu}.
 \label{eq:passcoh-splitter}
\end{equation}
In particular $c\alpha=2s\beta$.
The induced passive unitary sends a coherent product with
amplitudes $(x,y)$ to the coherent product with the transformed
amplitudes. This is exact by covariance of the displacement
operators under the unitary and invariance of vacuum (a common
global phase cancels). The signal phase rotation sends
$\ket\alpha$ to $\ket{\alpha e^{-ih}}$ with no extra scalar phase.
Thus the two branches after the rotation and beam splitter have
amplitude vectors
\begin{equation}
 u=(-s\beta,c\beta),\qquad
 v_h=(c\alpha e^{-ih}-s\beta,\ s\alpha e^{-ih}+c\beta).
 \label{eq:passcoh-vectors}
\end{equation}
The output is $\sqrt{1-b}\ket u+i\sqrt b\ket{v_h}$, with
$v_0$ replacing $v_h$ under the null. In the first (dark)
output, the two amplitudes under the null are exactly opposite,
$-s\beta$ and $s\beta$. The second (bright) amplitudes differ
by $s\alpha$. The actual PNR amplitude at outcome $(k,l)$ is
\begin{align}
 G(z;k,l)&=\exp[-(\abs{z_1}^2+\abs{z_2}^2)/2]\,
                   \frac{z_1^k z_2^l}{\sqrt{k!\,l!}},\notag\\
 F_h(k,l)&=\sqrt{1-b}\,G(u;k,l)+i\sqrt b\,G(v_h;k,l),
 \qquad P_h(k,l)=\abs{F_h(k,l)}^2 .
 \label{eq:passcoh-count}
\end{align}
All count sectors are included. No large-oscillator or homodyne
limit approximates these amplitudes.

The relative phase in \eqref{eq:passcoh-signal} is part of the
granted input coherence and relative convention. Under a change
of common optical phase each $F_h(k,l)$ is multiplied by the same
factor $e^{i(k+l)\varphi}$ for both of its branches. Thus
its probability is unchanged, as also follows from invariance
under $\G$. No additional absolute-phase record or optical
carrier is necessary. Independently randomized source phases
would be a different preparation, excluded by the contract.

\paragraph{Exact parity difference.}
Group the actual PNR outcomes by parity of $k$, summing over
all bright counts $l$. The associated observable is
$\Pi=(-1)^{n_{\rm dark}}\otimes I_{\rm bright}$. Its action on
a coherent product reflects the first amplitude. For
$M(h)=\langle u|\Pi|v_h\rangle$, the exact coherent overlap
formula gives
\begin{align}
 M(h)&=\exp[-\nu/2-2s^2R+\kappa e^{-ih}]
       =A_0\exp[\kappa(e^{-ih}-1)],\notag\\
 \kappa&=2sc\alpha\beta=c^2\nu,\qquad
 A_0=\exp(-s^2\nu/2).
 \label{eq:passcoh-M}
\end{align}
Indeed $\norm{u}^2=R$, $\norm{v_h}^2=R+\nu$ for the
Euclidean amplitude norms, and the reflected inner product is
$(c^2-s^2)R+2sc\alpha\beta e^{-ih}$. The second equality uses
$4s^2R=c^2\nu$. In particular
\[
 -\operatorname{Im}M(h)=A_0 e^{-\kappa(1-\cos h)}
                              \sin(\kappa\sin h).
\]
The vacuum branch parity is constant, and the other diagonal
parity expectation is $\exp(-2\abs{v_{h,1}}^2)$, where
$\abs{v_{h,1}}^2=s^2R+\kappa(1-\cos h)$.
The interference term of the parity mean is
$-2\sqrt{b(1-b)}\operatorname{Im}M(h)$ and vanishes at $h=0$.
Subtracting the null expectation from the alternative yields
\begin{align}
 \Delta_\Pi={}&
 2\sqrt{b(1-b)}\, A_0 e^{-\kappa(1-\cos h)}
                      \sin(\kappa\sin h)\notag\\
 &+b e^{-2s^2 R}\big[e^{-2\kappa(1-\cos h)}-1\big].
 \label{eq:passcoh-parity}
\end{align}
This is exact, including the tails of both coherent branches.
The binary parity law has probabilities $(1\pm\langle\Pi\rangle)/2$,
so its TV is $\abs{\Delta_\Pi}/2$. Grouping outcomes cannot
increase total variation; equivalently, apply the triangle
inequality on the even and odd subsets. Hence for this
\emph{actual} receiver
\begin{equation}
 \frac12\sum_{k,l\ge0}\abs{P_h(k,l)-P_0(k,l)}
 \ \ge\ \frac{\abs{\Delta_\Pi}}2.
 \label{eq:passcoh-parity-lower}
\end{equation}
This inequality neither discards uninformative outcomes nor
asserts finite-parameter equality.

\paragraph{Joint asymptotics at arbitrarily small angles.}
For $\nu=a\sigma$ and $h\sigma\to0$,
\[
 b\to0,\quad \frac{\kappa}{\nu}\to1,\quad
 \frac{s^2\nu}{2}=\frac{\nu^2}{2(4R+\nu)}\to\frac{a^2}{8},
 \qquad h\kappa\to0 .
\]
Also $\kappa(1-\cos h)\le \nu h^2/2\to0$, and the relative
sine factor satisfies
\begin{equation}
 \frac{\sin(\kappa\sin h)}{h\nu}
 =\sinc(\kappa\sin h)\,\frac{\sin h}{h}\,
       \frac{\kappa}{\nu}\ \longrightarrow 1 .
 \label{eq:passcoh-rel}
\end{equation}
The second line of \eqref{eq:passcoh-parity} has modulus
at most $2b\kappa(1-\cos h)\le Eh^2$, using
$1-e^{-x}\le x$ for $x\ge0$. Dividing it by
$2h\sqrt{E\sigma}$ gives an error at most
$\sqrt E\,h/(2\sqrt\sigma)\to0$. In particular no absolute
error independent of $h$ is being divided by a vanishing
target scale. It follows on every stipulated path that
\begin{equation}
 \frac{\abs{\Delta_\Pi}}{2h\sqrt{E\sigma}}
 \longrightarrow \sqrt a\,e^{-a^2/8}.
 \label{eq:passcoh-packet-limit}
\end{equation}
The right side vanishes at $a\downarrow0$ and $a\to\infty$,
and its logarithmic derivative is $1/(2a)-a/4$.
Its unique maximum is at $a=\sqrt2$, with value
$2^{1/4}e^{-1/4}=C_0$. Equations
\eqref{eq:passcoh-upper} and \eqref{eq:passcoh-parity-lower}
therefore squeeze both the optimum and this full-record witness
to \eqref{eq:passcoh-limit}. The setting
\eqref{eq:passcoh-splitter} depends only on $R$ for the
chosen $a$, and $s^2\sim 1/(2\sqrt{2R})$. The dark output
retains the branch sign as a photon-count parity; the bright
branch overlap supplies the finite-reference factor in
\eqref{eq:passcoh-packet-limit}. The proof uses the whole
photon distribution, not a cutoff.

\subsection{Uniform failure of the literal vacuum--Fock branch}

We prove \eqref{eq:passcoh-fock-limit} separately. Consider
a single integer $N\ge1$ and the signal
$\sqrt{1-b}\ket0+e^{i\varphi}\sqrt b\ket N$,
$0\le b\le1$, $bN\le E$.
The off-diagonal element of any mixed signal on this support
has modulus at most $\sqrt{b(1-b)}$ by positivity, so the
same upper bounds will apply to mixtures on the fixed support.

\paragraph{Normalized Wigner amplitudes and the actual full-count law.}
Up to input and output mode phase shifts, any $U(2)$ mixer
has the real form in \eqref{eq:passcoh-splitter} with arbitrary
$c,s\ge0$, $c^2+s^2=1$. This follows, including the
transparent and swapped endpoints, from orthogonality of
its columns and equality of opposite squared moduli.
In each total-number sector $t$, the phase shifts only
multiply rows or columns of its Fock matrix by unit-modulus
factors. The real matrix amplitude from
$\ket{n,t-n}$ to $\ket{k,t-k}$ is
\begin{equation}
 d_t(k,n)=
 \sqrt{\frac{k!(t-k)!}{n!(t-n)!}}\,
 [z^k](cz+s)^n(-sz+c)^{t-n},
 \label{eq:passcoh-wigner}
\end{equation}
where $[z^k]$ extracts the indicated polynomial coefficient.
This follows by transforming the two creation-operator
powers on vacuum and converting the output monomials to
normalized Fock vectors. The columns are orthonormal by
unitarity, and for $p=s^2$,
\[
 \abs{d_t(k,0)}^2=\binom tk p^k(1-p)^{t-k}.
\]
All statements below refer to the actual count probabilities
for this matrix, not a surrogate measurement.

In sector $t\ge N$ the two amplitudes, apart from
mode-phase factors, are
$\sqrt{(1-b)q_t}\,d_t(k,0)$ and
$e^{i\varphi}\sqrt{bq_{t-N}}e^{-ihN}d_t(k,N)$.
Their diagonal probabilities do not change with $h$;
sectors $t<N$ are uninformative. Bounding the changed cross
term by its modulus, summing and dividing by two gives
\begin{align}
 \TV_{\rm full}
 &\le 2\sqrt{b(1-b)}\abs{\sin(hN/2)}
       \sum_{t\ge N}\sqrt{q_tq_{t-N}}\,B(t,N,p),\notag\\
 B(t,N,p)&=\sum_{k=0}^t\abs{d_t(k,0)d_t(k,N)}\le1 .
 \label{eq:passcoh-fock-bound}
\end{align}
The last inequality is Cauchy--Schwarz. The phase-shift
freedoms of $U(2)$ cannot improve this bound; the modulus
of the changed signal coherence is
$2\sqrt{b(1-b)}\abs{\sin(hN/2)}$ at most. For a pure signal
and a real mixer it is possible to align the single
relative phase to attain \eqref{eq:passcoh-fock-bound}, but
we only need the upper bound. Mixed signals satisfy it
by the coherence bound above.

\begin{lemma}[Uniform vanishing of vacuum--Fock count affinity]
\label{lem:passcoh-affinity}
For integers $1\le N\le t$ with $N\to\infty$ and
$t/N\to\infty$,
\begin{equation}
 \sup_{0\le p\le1} B(t,N,p)\longrightarrow0 .
 \label{eq:passcoh-affinity-limit}
\end{equation}
\end{lemma}
\begin{proof}
Swapping output labels sends $p$ to $1-p$ and reverses $k$
without changing the affinity; hence restrict $p\le1/2$.
Let $X,Y$ have laws $\abs{d_t(k,0)}^2,\abs{d_t(k,N)}^2$,
respectively. The first is binomial with
$\mathbb E X=tp$ and $\operatorname{Var}X=tp(1-p)$.
The second is the spectral measure at $\ket{N,t-N}$ of
the output-count operator in the input sector. Writing
$a_A,a_B$ for the two input annihilation operators, this
operator is
\[
 \mathcal K_t=c^2 n_A+s^2 n_B-
     cs(a_A^\dagger a_B+a_B^\dagger a_A)
\]
restricted to total $t$. Its diagonal at index $n$ and the
magnitude of its neighboring entry are
\begin{align*}
 (\mathcal K_t)_{n,n}&=pt+(1-2p)n,\\
 \abs{(\mathcal K_t)_{n,n+1}}&=
              \sqrt{p(1-p)(n+1)(t-n)} .
\end{align*}
The off-diagonal sign can be removed by alternating basis
signs, which does not change the spectral measure. Its
first two moments in the selected state give exactly
\begin{align}
 m=\mathbb E Y&=pt+(1-2p)N,\notag\\
 \operatorname{Var}Y&=p(1-p)
        [(N+1)(t-N)+N(t-N+1)].
 \label{eq:passcoh-sector-moments}
\end{align}
For the variance, the squared norm of
$(\mathcal K_t-m)\ket{N,t-N}$ is the sum of the squared
neighboring entries. For any interval $J$ in the count
coordinate, splitting the affinity and applying
Cauchy--Schwarz gives
\begin{equation}
 B(t,N,p)\le
       \sqrt{\Pr(Y\in J)}+\sqrt{\Pr(X\notin J)} .
 \label{eq:passcoh-split}
\end{equation}
Take an arbitrary sequence of $(t,N,p)$ with the stated
limits. We exclude a subsequence with affinity bounded
away from zero.

\emph{Small mixing.} If along a subsequence $pt/N\to0$,
then $p\to0$ since $t/N\to\infty$. The two means differ
by $(1-2p)N\sim N$. Both variances are $o(N^2)$ by the
binomial formula and \eqref{eq:passcoh-sector-moments}
(the latter is at most $p(2Nt+t)$). With $J$ centered
at $tp$ and of radius $N/3$, Chebyshev's inequality
makes both terms of \eqref{eq:passcoh-split} vanish.
This includes $p=0$.

\emph{Remaining mixing.} Otherwise we may select a
subsequence for which $pt/N\ge\delta>0$. Put
\[
 \ell=\sqrt{p(1-p)N(t-N)} .
\]
Because $p\le1/2$ and $t/N\to\infty$, $\ell$ is bounded
below by a positive constant times $N$. Consider the
spectral measure of $(\mathcal K_t-mI)/\ell$ at the input
basis vector indexed by $N$. At row $N+j$ for any fixed
integer $j$ its diagonal tends to zero, being
$(1-2p)j/\ell$. Its neighboring entry in magnitude is
\[
 \sqrt{\frac{(N+j+1)(t-N-j)}{N(t-N)}}\longrightarrow1 .
\]
Both boundaries recede because $N,t-N\to\infty$.
After removing the signs, the diagonal entry of each
fixed integer power $r$ of this matrix is a finite sum
of paths staying within $r$ of the initial row. Paths
with a diagonal step vanish in the limit; the others
have the two-sided unit adjacency coefficients. Thus
the moments of $(Y-m)/\ell$ converge to $0$ for odd $r$
and $\binom{2q}{q}$ for $r=2q$. These are the moments of
$2\cos U$ for $U$ uniform on $[0,2\pi]$, an atomless
arcsine law on $[-2,2]$.

Bounded second moments give tightness; bounded higher even
moments give uniform integrability of each fixed power.
Every subsequential weak limit has the above moments.
They determine the law: the even moments are at most
$2^{2q}$, forcing support in $[-2,2]$ by Markov's
inequality as $q\to\infty$, where equality of polynomial
integrals determines a finite measure. Hence
$(Y-m)/\ell$ converges weakly to the atomless arcsine
law, even along this changing-mixer sequence.

Now take $J$ centered at $tp$ with radius
$M\sqrt{tp(1-p)}$ for any fixed $M>0$.
In the standardized $Y$ coordinate its interval length is
\[
 \frac{2M}{\sqrt{N(1-N/t)}}\longrightarrow0 .
\]
Weak convergence to an atomless law implies that the
probability of such shrinking intervals tends to zero
regardless of their centers: tightness handles escaping
centers, while bounded centers admit a convergent
subsequence and the closed-set weak-convergence inequality
bounds the upper probability by the limiting mass of
any neighborhood of the limiting center. Shrinking that
neighborhood gives zero. Thus $\Pr(Y\in J)\to0$,
whereas Chebyshev gives $\Pr(X\notin J)\le1/M^2$.
Equation~\eqref{eq:passcoh-split} yields
$\limsup B(t,N,p)\le1/M$ for every $M>0$, hence zero.

Every putative sequence with affinity bounded away from
zero admits a subsequence in one of these two cases.
The contradiction proves uniformity over $p$, including
settings approaching the endpoints at arbitrary rates.
\end{proof}

\paragraph{All sectors and all gaps.}
The global sine estimate and the first-moment constraint
give \[ 2\sqrt{b(1-b)}\abs{\sin(hN/2)}\le h\sqrt{EN}, \]
even when $hN$ is not small. Consequently
\begin{equation}
 \frac{\TV_{\rm full}}{h\sqrt{E\sigma}}
 \le \sqrt{N/\sigma}
       \sum_{t\ge N}\sqrt{q_tq_{t-N}}\,B(t,N,p) .
 \label{eq:passcoh-fock-norm}
\end{equation}
Fix $0<\eta<A<\infty$ and partition gaps into three
ranges. If $N<\eta\sigma$, the sum in
\eqref{eq:passcoh-fock-norm} is at most one, by
$B\le1$ and Cauchy--Schwarz over sectors. The bound is
$\sqrt\eta$.

For $\eta\sigma\le N\le A\sigma$, restrict first to
$R/2\le t\le2R$. There $N\to\infty$ and
$t/N\to\infty$ uniformly, so
\eqref{eq:passcoh-affinity-limit} makes the supremum of
$B$ over these integers and all $p$ tend to zero
(otherwise select a violating sequence).
The omitted sector contribution to the sum in
\eqref{eq:passcoh-fock-norm} is bounded by
\[
 \sqrt{\Pr(J_R\notin[R/2,2R])}\le 2/\sqrt R,
 \qquad J_R\sim\operatorname{Poisson}(R),
\]
using Cauchy--Schwarz with the entire shifted law of mass
one, and Chebyshev with variance $R$.
Since the prefactor is at most $\sqrt A$, the middle
range has vanishing bound uniformly.

For $N>A\sigma$, at least one of
$\abs{t-R}$ and $\abs{t-N-R}$ is at least $N/2$.
Split the sum using these two conditions (overlap is
harmless). Cauchy--Schwarz and the Poisson variance give
\begin{equation}
 \sum_{t\ge N}\sqrt{q_tq_{t-N}}
 \le2\sqrt{\Pr(\abs{J_R-R}\ge N/2)}
 \le4\sigma/N.
 \label{eq:passcoh-large-gap}
\end{equation}
The bound in \eqref{eq:passcoh-fock-norm} is at most
$4\sqrt{\sigma/N}\le4/\sqrt A$. Thus at fixed $\eta,A$
take $R\to\infty$, then $\eta\downarrow0$ and
$A\to\infty$. The supremum over all legal signal
weights, phases, integer gaps and passive settings
vanishes. The argument is uniform in positive $h$ by
the global sine estimate, and in particular proves
\eqref{eq:passcoh-fock-limit} on the joint subcritical
paths. The preceding obstruction and the packet lower
bound complete Theorem~\ref{thm:passcoh}.

\subsection{Measurement distinction and scope}

Coherent mixing and parity-sensitive counting are established
optical methods: Banaszek and W\'odkiewicz~\cite{banaszek1996}
use photon counting to probe phase-space distributions,
and Thekkadath \emph{et al.}~\cite{thekkadath2020}
demonstrate coherent mixing and PNR at both outputs in a
weak-field homodyne receiver. Tyc and Sanders~\cite{tyc2004}
derive a quadrature read from photon counts with a coherent
oscillator. Here the optimizing signal is changing with
$R$, the splitter is highly unbalanced, and discrete
parity rather than a limiting quadrature is used. The
specific contribution is the equality of the passive and
all-invariant \emph{subcritical leading coefficients}
for a coherent reference, together with the obstruction
for the literal two-number branch that attains the latter
coefficient with unrestricted invariant effects.
It is not a claim of novelty of displaced parity or
coherent mixing. The fixed-reference number law, first
moment constraint, and two-output receiver are all essential
parts of the comparison.

No finite-parameter optimality of this signal or equality
of full count TV with parity TV at finite parameters is
asserted. No rate for the uniform affinity limit is
required or claimed. The obstruction concerns one support
$\{0,N\}$, not general many-number signal states. This
section does not determine passive optimality outside
$h\sqrt R\to0$, nor assert a result about loss, preparation
cost or phase-calibration resources. The relative
preparation convention and ideal measurement assumptions
are exactly those of the preceding sections.